\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.82in,top=0.80in,bottom=0.75in,headheight=14pt,headsep=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\IfFileExists{libertine.sty}{%
  \IfFileExists{newtxmath.sty}{\usepackage{libertine}\usepackage[libertine]{newtxmath}}{\usepackage{lmodern}}%
}{\usepackage{lmodern}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.pathreplacing}
\usepackage{array}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{subcaption}
\usepackage[round,authoryear]{natbib}
\definecolor{link}{RGB}{27,65,112}
\definecolor{accent}{RGB}{168,42,42}
\definecolor{tealacc}{RGB}{22,110,104}
\definecolor{boxbg}{RGB}{245,247,250}
\definecolor{muted}{RGB}{95,103,115}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered=true,
pdftitle={A Strategyproof 6-Approximation for Three Facilities in Euclidean Space},
pdfauthor={Jianhao Jia, Mengfan Ma, Bo Peng},
pdfsubject={Randomized facility location without transfers},
pdfkeywords={strategyproofness in expectation, three facilities, social cost, Euclidean space}]{hyperref}
\usepackage{cleveref}
\crefname{equation}{eq.}{eqs.}
\crefname{enumi}{part}{parts}
\crefname{mechanism}{mechanism}{mechanisms}
\Crefname{mechanism}{Mechanism}{Mechanisms}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\deq}{\coloneqq}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{mechanism}[theorem]{Mechanism}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\allowdisplaybreaks[2]
\AddToHook{cmd/appendix/after}{\setlength{\emergencystretch}{3em}}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
 {1.55ex plus .35ex minus .2ex}{-.65em}{\normalfont\normalsize\bfseries}}
\makeatother
\title{A Strategyproof $6$-Approximation for Three Facilities in $\R^d$}
\author{%
  Jianhao Jia & Mengfan Ma & Bo Peng \\
  \small The University of Hong Kong &
  \small Central China Normal University &
  \small Tel Aviv University \\[-2pt]
  \footnotesize \href{mailto:jianhao@hku.hk}{jianhao@hku.hk} &
  \footnotesize \href{mailto:mengfanma1@gmail.com}{mengfanma1@gmail.com} &
  \footnotesize \href{mailto:ahqspbo@gmail.com}{ahqspbo@gmail.com}
}
\date{}
\begin{document}
\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}
\thispagestyle{plain}
\makeatletter
\begin{center}
 {\LARGE\bfseries \@title\par}
 \vskip 1.25em
 {\large\setlength{\tabcolsep}{0pt}%
  \begin{tabular}{*{3}{>{\centering\arraybackslash}p{.333\linewidth}}}
    \@author
  \end{tabular}\par}
 \vskip .75em
\end{center}
\makeatother

\begin{abstract}
We study the placement of three facilities in Euclidean space without monetary
transfers. Each agent reports a point in $\R^d$ and incurs a cost equal to the
distance from her true location to the nearest opened facility. We present an
anonymous randomized mechanism that is strategyproof in expectation and
achieves a worst-case approximation ratio of~$6$ for social cost in every
Euclidean dimension. The mechanism opens one facility at a uniformly random
agent's report and samples the remaining two jointly from a pair lottery that
discounts closely spaced candidates. Crucially, this pair lottery is
strategyproof in expectation for every fixed choice of the first facility. A
sharp bound on how a pair's weight responds to moving one endpoint drives both
the incentive analysis and a short approximation proof, and a four-site
instance on the line shows that the factor of~$6$ is tight for our mechanism.
\end{abstract}
\vspace{-.6em}

\section{Introduction}\label{sec:intro}

In the $k$-facility location game, a planner elicits the locations of $n$
strategic agents and opens $k$ facilities. Each agent wants a facility as close
as possible to her true location, whereas the planner seeks to minimize the
\emph{social cost}: the sum of all agents' distances to their nearest opened
facilities. Following \citet{PT2009}, we ask how closely a strategyproof
mechanism can approximate the minimum social cost without resorting to monetary
transfers.

For three facilities ($k=3$), deterministic mechanisms run into severe
impossibility results. Even on the real line, no anonymous deterministic
strategyproof mechanism achieves a finite approximation ratio once $n>3$
\citep{FTdet}; in the Euclidean plane,
\citet{Lin2026} established the same impossibility without even
assuming anonymity. Randomization overcomes this barrier: on the line, the
Equal Cost mechanism of \citet{FTconcave} is group
strategyproof and gives an $n$-approximation for any number of facilities.
Achieving a constant approximation ratio independent of~$n$, however, has
proved far more delicate.

For two facilities ($k=2$), \citet{LSWZ2010} introduced
the \emph{Proportional} mechanism: open the first facility at a uniformly
random report, and draw the second report with probability proportional to its
distance from the first. This simple rule is strategyproof in expectation and
guarantees a $4$-approximation in every metric space. One might hope to handle
three facilities by iterating the same idea—sampling a third report in
proportion to its distance to the nearer of the first two facilities—but
\citet{LSWZ2010} showed that this greedy extension is manipulable
even on the line.

\looseness=-1
Joint sampling overcomes this difficulty on the line. For $x<y<z$, the
\emph{gap product} is $(y-x)(z-y)$. The \emph{Random-Anchor Volume} mechanism
of \citet{AMS2026} selects a uniform random agent as anchor
and draws the remaining pair in proportion to the gap product of the triple.
It is strategyproof in expectation and gives an $8$-approximation.

For general $k\ge2$, \citet{AMS2026} also suggested sampling all
$k$ reports jointly in proportion to the product of consecutive gaps and
stated a $2k$ bound. \citet{Jia2026} and
\citet{CLW2026} proved that this bound is tight and
that the resulting \emph{Product-Gap} mechanism is strategyproof in expectation
for $k=3$, giving a factor of~$6$. For $k\ge4$, both the anchored
\citep{AMS2026} and unanchored \citep{Jia2026} rules
are manipulable.

\looseness=-1
The two consecutive gaps of a triple on the line are the two shortest sides
of its degenerate triangle. Can a lottery based only on pairwise Euclidean
distances retain strategyproofness in expectation and the factor of~$6$ in
every~$\R^d$?

\subsection{Our result and techniques}

We answer this question affirmatively. Our \emph{uniform-host mechanism}~$H$
selects an agent uniformly at random to host the first facility and then draws
the remaining two facilities jointly from a distance-based pair lottery.
Theorem~\ref{thm:uniform} shows that $H$ is strategyproof in expectation and
has an approximation ratio of exactly~$6$ in every Euclidean dimension
$d\ge 1$, with tightness witnessed already on the line (for $H$ itself).

\begin{table}[t]
\centering
\small
\caption{Comparison of randomized mechanisms for three-facility location
  without monetary transfers under the social-cost objective. Here $n$ is the
  number of agents, $d\ge 1$ is an arbitrary Euclidean dimension, and SP
  abbreviates strategyproof. Group strategyproofness here rules out a joint
  deviation that strictly lowers every coalition member's expected cost.}
\label{tab:comparison}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Mechanism & Domain & Incentive guarantee & Approx.\ ratio \\
\midrule
Equal Cost \citep{FTconcave} & Line ($\R$) & Group strategyproof & $n$ \\
Random-Anchor Volume \citep{AMS2026} & Line ($\R$) & SP in expectation & $8$ \\
Product-Gap \citep{Jia2026,CLW2026} & Line ($\R$) & SP in expectation & $6$ (tight) \\
Uniform-Host $H$ (Theorem~\ref{thm:uniform}) & Euclidean ($\R^d$) & SP in expectation & $6$ (tight) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The pair lottery.}
For a fixed host, the raw product of two candidates' distances to the host
would be too generous to pairs of nearly coincident candidates. We therefore
apply a continuous, piecewise smooth discount when the candidates are close,
keeping the pair weight within a factor of~$2$ of the product of the triangle's
two shortest sides. The key technical property of this weight is a sharp
endpoint-sensitivity bound (Lemma~\ref{lem:endpoint}) controlling how much a
pair's weight can grow when one of its endpoints moves. Using this bound
together with a Euclidean Gram-kernel analysis, we show that the pair lottery
is strategyproof in expectation for \emph{every} fixed host
(Theorem~\ref{thm:fixed}).

\paragraph{The approximation guarantee.}
Remarkably, the same endpoint bound also drives a short approximation proof.
Given an optimal $3$-facility clustering, any quadruple consisting of the host
and three nonhost points must place at least two points in the same cluster.
When a nonhost point shares a cluster with the host, a direct weight comparison
suffices; when two nonhost points share a cluster away from the host,
Lemma~\ref{lem:endpoint} controls the resulting cost. Averaging over the
uniform host yields the factor of~$6$. In the tight line instance of
Section~\ref{sec:tight}, a heavy site with $N$ agents sits next to a single
agent at distance~$\varepsilon$. Although this agent is chosen as host with
probability only $1/(N+3)$, the expected social cost conditional on her selection
is asymptotically $N$ times that conditional on a host at~$0$. Thus the two
central sites contribute equally to the limiting ratio of~$6$.

\section{Related work}\label{sec:related}

\paragraph{From median rules to approximation.}
With one facility on the line, choosing the median report minimizes social cost
and makes truthful reporting a dominant strategy. For even $n$ we use the
lower median, also when taking medians coordinate-wise. The median belongs to the
family of generalized median rules characterized by \citet{Moulin1980} for
voting rules that depend only on the peaks of single-peaked preferences.
On trees, \citet{SV2002} characterize onto strategyproof rules through
consistent families of generalized median rules on paths.
Even on the line, changing the objective alters the role of randomization.
For maximum distance and $n\ge2$, \citet{PT2009} show that the optimal
deterministic strategyproof ratio is~$2$. Choosing each extreme report with
probability $1/4$ and their midpoint with probability $1/2$ achieves the
optimal randomized ratio of~$3/2$.
For a broader survey, see \citet{CFLW2021}.

\paragraph{One facility in Euclidean space.}
In the plane with an odd number of agents, \citet{PVS1992} characterize the
anonymous, Pareto-optimal, deterministic strategyproof rules as coordinate-wise
medians in some orthogonal coordinate system. For total Euclidean distance,
\citet{GH2023} establish the optimality of the coordinate-wise median among
anonymous deterministic strategyproof mechanisms, and
\citet[Theorem~1]{Lin2026} removes the anonymity assumption for $n\ge3$.
The worst-case ratio over all population sizes is
$\sqrt{2}$ in the plane. In arbitrary dimension, \citet{GJ2025} prove a
dimension-independent bound of $\sqrt{6\sqrt{3}-8}<1.55$ for this rule.

In the plane, \citet{Barak2026} improves the ratio to $4/\pi$ by choosing
the axes uniformly at random. Every fixed choice of axes gives a strategyproof
rule. In our setting, even after fixing the host, a report can change the
normalizing constant and hence the probabilities of pairs that exclude the
reporting agent. Theorem~\ref{thm:fixed} shows that no deviation can lower
the agent's expected distance to the nearest facility.

\paragraph{Preferences and information.}
The nearest-facility convention matters when several facilities are available.
For instance, \citet{KVZ2022} study two distinct facilities on a discrete line.
Agents privately report which facilities they approve, and each agent's cost
is the sum of her distances to the approved facilities. In our setting, locations are
private and the facilities are interchangeable, so a single nearby facility
suffices. A separate line of work gives the planner a prediction of an optimal
location. \citet{ABGOT2022} study the trade-off between performance with an
accurate prediction and worst-case performance. \citet{BGS2024} investigate
how randomization and the type of prediction affect this trade-off for maximum
distance.

\paragraph{Strategic clustering.}
One way to locate several facilities is to compute an optimal clustering and
then select a representative of each cluster. The difficulty is that a report
can change the clustering itself. On the line, \citet{FP2022} obtain a
strategyproof $2$-approximation by choosing a uniformly random agent in each
optimal cluster, assuming $5$-perturbation stability of the true instance and
restricting deviations to reports that pass a cluster-separation test.
Another approach changes what a selected agent may do. In the
\emph{winner-imposing} model of \citet{FT2013}, an agent selected to host a
facility must use the facility at her report. Under this restriction, iterating
Proportional gives a strategyproof $4k$-approximation. Here every agent can
use the closest facility after any deviation, and the optimal clusters enter
only in the approximation analysis.

\paragraph{Omitting one report.}
When $k=n-1$ and reports are distinct, a mechanism that opens facilities at
$k$ reported sites need only decide whom to leave out. In arbitrary metrics, \citet{EGNPS2011} omit
an agent with probability inversely proportional to her nearest-neighbor
distance and obtain an $n/2$-approximation. \citet{CLW2026} use inverse
squared distances and obtain a ratio of order $\sqrt n$. On the line, the
\emph{Pick the Loser} mechanism of \citet{FTconcave} achieves a factor of~$2$.
For three facilities, this regime covers only the four-agent case.

\paragraph{Sampling one report or a pair.}
Our host selection is the random dictator rule, which by itself gives a
$(2-2/n)$-approximation for one facility on networks \citep{AFPT2009}.
For two facilities, the \emph{Global Pair} rule of \citet{MP2026} samples
an unordered pair with probability proportional to its distance. Choosing
Proportional with probability $2/3$ and Global Pair with probability $1/3$
gives a strategyproof $11/3$-approximation on
Ptolemaic spaces, which include all Euclidean spaces. Within this family
of fixed mixtures, the optimal ratio is $(74+4\sqrt{3})/23$ both on the
line \citep{Jia2026} and on Ptolemaic spaces \citep{CLW2026}.

Could we simply choose a uniform host and run Global Pair on the remaining
agents? Consider reports $0,1,1+\varepsilon,2$ with $0<\varepsilon\le1/2$.
Conditional on the host being at~$1$, the three pair weights sum to~$4$.
Thus the pair $\{1+\varepsilon,2\}$ is chosen with probability
$(1-\varepsilon)/4$, leaving the agent at~$0$ at distance~$1$. Since this
host is chosen with probability $1/4$, the expected social cost is at least
$(1-\varepsilon)/16$ while the optimum is~$\varepsilon$. The ratio is
unbounded. Section~\ref{sec:rule} shows that the product of the distances to
the host also fails on this profile.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Model and objective.}
There are $n$ agents, indexed by $i\in\{1,\ldots,n\}$. Each agent~$i$ has a
private true location $x_i\in\R^d$ and submits a report $y_i\in\R^d$. A
(randomized) mechanism~$M$ maps the report profile $\mathbf{y}=(y_1,\ldots,y_n)$
to a probability distribution over nonempty facility sets $F\subset\R^d$ of
size at most~$3$. Given~$F$, an agent at~$x$ incurs cost
$d(x,F)\deq\min_{f\in F}\norm{x-f}$, where $\norm{\cdot}$ denotes the Euclidean
norm. We write $d_{ij}\deq\norm{i-j}$ for the distance between points $i$ and
$j$, identifying an agent label with its reported location whenever no
ambiguity arises.

A randomized mechanism~$M$ is \emph{strategyproof in expectation} if no agent
can strictly lower her expected cost by misreporting: for every agent~$i$,
every true location $x_i\in\R^d$, every profile $\mathbf{y}_{-i}$ of the other agents' reports, and every
alternative report $z\in\R^d$,
\[
  \E\bigl[d(x_i,M(x_i,\mathbf{y}_{-i}))\bigr]
  \le \E\bigl[d(x_i,M(z,\mathbf{y}_{-i}))\bigr].
\]
On a truthful instance $I=(x_1,\ldots,x_n)$, the optimal social cost is
$\OPT_3(I)\deq\min_{1\le |F|\le 3}\sum_{i=1}^n d(x_i,F)$, where the at most
three facilities in~$F$ may be placed anywhere in $\R^d$. We benchmark against
the optimal mean cost $C_I\deq\OPT_3(I)/n$. The \emph{approximation ratio} of a
mechanism is the supremum, over all finite instances~$I$ with $C_I>0$, of its
expected mean cost divided by~$C_I$ (equivalently, expected total social cost
divided by $\OPT_3(I)$). A finite ratio also requires zero expected cost
whenever $C_I=0$; accordingly, whenever a report profile contains at most three
distinct locations, our mechanism simply opens a facility at every distinct
reported site.

\paragraph{Measure and integral conventions.}
Because the host is drawn uniformly from the agents, a site reported by $m$
agents carries mass $m/n$. Let $\mu$ denote the uniform probability measure on
agent labels (or equivalently the induced discrete probability measure on
distinct sites, with $\mu_i$ the mass of label or site~$i$). To keep
multi-agent sums compact, we write integrals with respect to independent draws
from~$\mu$ and suppress the measure when clear from context:
\[
  \int f_i \deq \sum_i \mu_i f_i,
  \qquad
  \iint f_{ij} \deq \sum_{i,j} \mu_i\mu_j f_{ij},
  \qquad
  \int_A f_i \deq \sum_{i\in A} \mu_i f_i.
\]
Restrictions to a subset~$A$ retain the original unnormalized masses $\mu_i$
(so $\int_A 1 = \mu(A)$). Double integrals include diagonal terms $i=j$, which
vanish whenever the integrand contains a pair weight $W_h(i,j)$ (defined in
\Cref{sec:rule}) because $W_h(i,i)=0$. We also write $(a)_+\deq\max(a,0)$ for the positive part of a real number~$a$.

\paragraph{Ptolemy's inequality.}
A metric space is \emph{Ptolemaic} if every four points $i,j,k,l$ satisfy
\[
  d_{ij}d_{kl}\le d_{ik}d_{jl}+d_{il}d_{jk}.
\]
We make repeated use of this property, following the two-facility analyses of
\citet[Theorem~3.1]{MP2026} and \citet[Section~3.1]{CLW2026}. In Euclidean
space $\R^d$, Ptolemy's inequality follows immediately from inversion in the
unit sphere: translate~$l$ to the origin, assume $i,j,k\ne 0$, and map each
$v\ne 0$ to $\tilde v\deq v/\norm{v}^2$. Expanding the squared norm gives
\[
  \norm{\tilde i-\tilde j}^2
  = \frac{1}{\norm{i}^2} - \frac{2\ip{i}{j}}{\norm{i}^2\norm{j}^2}
    + \frac{1}{\norm{j}^2}
  = \frac{\norm{i-j}^2}{\norm{i}^2\norm{j}^2},
  \qquad\text{so }\;
  \norm{\tilde i-\tilde j} = \frac{d_{ij}}{\norm{i}\norm{j}}.
\]
Applying the triangle inequality
$\norm{\tilde i-\tilde j}\le\norm{\tilde i-\tilde k}+\norm{\tilde k-\tilde j}$
and clearing denominators yields $d_{ij}\norm{k}\le d_{ik}\norm{j}+d_{jk}\norm{i}$,
which is Ptolemy's inequality since $\norm{i}=d_{il}$, $\norm{j}=d_{jl}$, and
$\norm{k}=d_{kl}$; the degenerate cases in which~$l$ coincides with $i$, $j$,
or~$k$ follow by continuity.

\section{A tight 6-approximation with a uniform host}\label{sec:rule}

As in the Random-Anchor Volume mechanism \citep{AMS2026}, we begin by opening
one facility at the report of a uniformly random agent, whom we call the
\emph{host}. The central design question is how to sample the remaining two
facilities in Euclidean space.

Suppose the host is at~$h$ and two candidate reports are at $j$ and~$k$,
forming a triangle with side lengths $r\deq d_{hj}$, $s\deq d_{hk}$, and
$t\deq d_{jk}$. Weighting the pair simply by the product $rs$ favors candidates
far from~$h$, but it fails badly when two candidates are close to each other.
For instance, fix $0<\varepsilon\le 1/2$, place four agents on the line at $0, 1, 1+\varepsilon, 2$ and
condition on host $h=0$. The three unordered nonhost pairs $\{1,1+\varepsilon\}$,
$\{1,2\}$, and $\{1+\varepsilon,2\}$ have raw product weights $1+\varepsilon$,
$2$, and $2(1+\varepsilon)$, totaling $5+3\varepsilon$. Thus the redundant pair
$\{1,1+\varepsilon\}$ is chosen with probability
$(1+\varepsilon)/(5+3\varepsilon)$, stranding the agent at~$2$ at distance
$1-\varepsilon$ from the nearest facility even though the optimal social cost
is only~$\varepsilon$.

To prevent nearly coincident candidates from absorbing constant probability, we
discount the pair weight whenever $t$ is small compared with $\sqrt{rs}$.
Specifically, we want the weight to scale like $t\sqrt{rs}$ in that regime—so
that it vanishes linearly as $j$ and~$k$ merge—while remaining well-behaved
under single-endpoint perturbations (as captured by Lemma~\ref{lem:endpoint}).
This leads to the following mechanism.

\begin{mechanism}[Uniform host, $H$]\label{mech:uniform}
If there are at most three distinct reported sites, open a facility at each
distinct site. Otherwise, choose an agent uniformly at random and open a
facility at her report~$h$. Then sample an unordered pair of distinct agents
$\{j,k\}$ with probability proportional to
\begin{equation}\label{eq:rule}
  W_h(j,k) \deq \min\Bigl\{rs,\; t\bigl(\sqrt{4rs+t^2}-t\bigr)\Bigr\},
  \qquad\text{where } (r,s,t)\deq(d_{hj},d_{hk},d_{jk}),
\end{equation}
and open the remaining two facilities at their reports.
\end{mechanism}

Three basic properties of $W_h(j,k)$ (illustrated in
Figure~\ref{fig:weight-and-tight}(a)) will be useful throughout. First,
rationalizing the second branch for $rs>0$ gives
\[
  t\bigl(\sqrt{4rs+t^2}-t\bigr)
  = \frac{4rst}{\sqrt{4rs+t^2}+t}.
\]
Comparing this expression with $rs$ shows that the discounted branch is
strictly smaller precisely when $t\sqrt{4rs+t^2}<rs+t^2$, which after squaring
simplifies to $rs>2t^2$. Hence $W_h(j,k)=rs$ whenever $t\ge\sqrt{rs/2}$, while
$W_h(j,k)\sim 2t\sqrt{rs}$ as $t/\sqrt{rs}\to 0^+$. Second, $W_h(j,k)>0$ if
and only if $h,j,k$ lie at three distinct sites; moreover, even on the line,
the weight of a triple depends on which site acts as host (for example,
$W_0(1,2)=2$ whereas $W_1(0,2)=1$). Third, for any fixed host, all pair weights
can be computed in $O(n^2 d)$ operations.

\begin{theorem}\label{thm:uniform}
The uniform-host mechanism~$H$ is strategyproof in expectation. Its
approximation ratio is~$6$ in every Euclidean dimension, and this bound is
tight even on the line.
\end{theorem}

\begin{figure}[t]
\centering
\begin{subfigure}[b]{0.46\textwidth}
\centering
\begin{tikzpicture}[>=Stealth, font=\small]
  \coordinate (H) at (0.3,0.40);
  \coordinate (J) at (4.4,1.68);
  \coordinate (K) at (4.8,0.45);

  \fill[boxbg] (H) -- (J) -- (K) -- cycle;
  \draw[thick,link] (H) -- (J) node[pos=0.56,above,sloped,inner sep=2pt] {$r=d_{hj}$};
  \draw[thick,link] (H) -- (K) node[midway,below,sloped,inner sep=2pt] {$s=d_{hk}$};
  \draw[thick,accent] (J) -- (K) node[midway,right,inner sep=3pt] {$t=d_{jk}$};

  \fill[link] (H) circle (2.8pt) node[below left=2pt] {host $h$};
  \fill[accent] (J) circle (2.4pt) node[right=3pt] {$j$};
  \fill[accent] (K) circle (2.4pt) node[below right=1pt] {$k$};

  \node[anchor=north west,align=left,font=\footnotesize,
        draw=black!15,rounded corners=2pt,fill=white,inner sep=4.5pt]
    at (-0.15,3.55) {%
      $t \ge \sqrt{rs/2}$:\; $W_h=rs$\\[2pt]
      $t < \sqrt{rs/2}$:\; $W_h=\dfrac{4rst}{\sqrt{4rs+t^2}+t}$%
    };
\end{tikzpicture}
\caption{Host-conditioned pair weight $W_h(j,k)$.}
\label{fig:weight-regimes}
\end{subfigure}
\hfill
\begin{subfigure}[b]{0.51\textwidth}
\centering
\begin{tikzpicture}[>=Stealth, font=\small]
  \node[align=center,font=\footnotesize,text=muted] at (3.4,3.0)
    {Hosts $0$ and $\varepsilon$ each contribute $3$\\to the limiting ratio of $6$.};

  \draw[thick,black!65] (0.05,1.25) -- (6.75,1.25);

  \coordinate (L1) at (0.65,1.25);
  \coordinate (Z0) at (2.75,1.25);
  \coordinate (EP) at (4.15,1.25);
  \coordinate (R1) at (6.20,1.25);

  \fill[black!75] (L1) circle (2.4pt);
  \fill[link]     (Z0) circle (4.5pt);
  \fill[accent]   (EP) circle (2.6pt);
  \fill[black!75] (R1) circle (2.4pt);

  \node[below=5pt] at (L1) {$-1$};
  \node[below=5pt,text=link] at (Z0) {$0$};
  \node[below=5pt,text=accent] at (EP) {$\varepsilon$};
  \node[below=5pt] at (R1) {$1+\varepsilon$};

  \node[above=6pt,font=\footnotesize] at (L1) {mass $1$};
  \node[above=7pt,font=\footnotesize\bfseries,text=link] at (Z0) {mass $N$};
  \node[above=6pt,font=\footnotesize\bfseries,text=accent] at (EP) {mass $1$};
  \node[above=6pt,font=\footnotesize] at (R1) {mass $1$};

  \draw[decorate,decoration={brace,amplitude=4pt,mirror},black!60]
    (0.70,0.58) -- (2.70,0.58) node[midway,below=4pt,font=\footnotesize] {$1$};
  \draw[decorate,decoration={brace,amplitude=3.5pt,mirror},accent]
    (2.80,0.58) -- (4.10,0.58) node[midway,below=4pt,font=\footnotesize,text=accent] {$\varepsilon$};
  \draw[decorate,decoration={brace,amplitude=4pt,mirror},black!60]
    (4.20,0.58) -- (6.15,0.58) node[midway,below=4pt,font=\footnotesize] {$1$};
\end{tikzpicture}
\caption{Tight line instance for $H$ ($\varepsilon=N^{-2}$).}
\label{fig:tight-line}
\end{subfigure}
\caption{(a)~Pair weight $W_h(j,k)$ in Mechanism~\ref{mech:uniform}, which
  discounts pairs whose separation $t$ is small relative to $\sqrt{rs}$.
  (b)~Tight four-site instance on the line (Section~\ref{sec:tight}), where the
  rare site~$\varepsilon$ accounts for half of the limiting ratio.}
\label{fig:weight-and-tight}
\end{figure}

\subsection{Strategyproofness}

To verify strategyproofness, fix an agent~$i$. If $i$ herself is chosen as the
host, truthful reporting guarantees a facility at her true location and hence
zero cost. If another agent is chosen as the host, then the host's identity and
location do not depend on $i$'s report. Moreover, when there are at most three
distinct reported sites, choosing a host uniformly and serving all remaining
distinct nonhost sites produces the exact same outcome as the direct rule in
Mechanism~\ref{mech:uniform}—even if a deviation changes the number of distinct
sites. Consequently, it suffices to prove that the pair lottery is
strategyproof in expectation for every fixed host~$h$. We state this result for
arbitrary fixed positive agent weights, so that it applies directly both to
individual agents and to aggregated site masses.

\begin{theorem}\label{thm:fixed}
Fix a facility at~$h$ and positive agent weights $w_j$ independent of the
reports. Drawing the remaining two facilities as an unordered pair $\{j,k\}$
with probability proportional to $w_j w_k W_h(j,k)$ (and serving all distinct
nonhost sites directly if there are at most two) is strategyproof in
expectation.
\end{theorem}

\citet[Section~4.1]{AMS2026} established an analogous fixed-anchor guarantee
for the gap product on the line. With our Euclidean weights $W_h(j,k)$, a
deviating agent can increase the weights of pairs containing her, and proving
that these weight increases never pay off requires new geometric tools. Below
we outline the four steps of the proof of Theorem~\ref{thm:fixed}, whose full
details appear in Appendices~\ref{sec:fixed}--\ref{sec:exterior}.

\paragraph{1.\ From deviation gains to a truncated cost inequality.}
Fix the host (which we denote by~$o$ in Appendix~\ref{sec:fixed} to avoid
clashing with distance notation), the deviating agent's true location~$x$, and
an alternative report $z\ne x$ at distance $\delta\deq d_{xz}$. Let $\mu_j$ be
the total weight of the other agents reporting site~$j$. For each such site, put
$h_j\deq\min(d_{ox},d_{xj})$, $b_j\deq\min(\delta,h_j)$ (the cost of serving~$x$
from $\{o,z,j\}$), $U_j\deq W_o(x,j)$ and $V_j\deq W_o(z,j)$. If pairs of
other agents have zero total weight, truthful reporting costs zero. Otherwise
let $\ell$ be the baseline expected cost at~$x$ induced by those pairs alone.
Cross-multiplying the expected costs shows that for any finite positive weight
of the deviating agent it suffices to prove the linear inequality
\[
  \sum_j \mu_j G_j \le 0,
  \qquad\text{where}\quad
  G_j \deq (\ell - b_j)V_j - \ell U_j.
\]
A site~$j$ can produce a positive gain $G_j>0$ only if moving the endpoint from
$x$ to~$z$ boosts the pair weight enough to beat the baseline cost~$\ell$. Our
first geometric ingredient is a sharp endpoint-sensitivity bound
(Lemma~\ref{lem:endpoint}, proved in Appendix~\ref{sec:endpoint}): for all
points $o,i,j,k$ with $j\notin\{o,k\}$,
\[
  W_o(i,k) \le W_o(j,k)\!\left(1 + \frac{d_{ij}}{\min(d_{oj},d_{jk})}\right).
\]
Applying this bound from $x$ to~$z$ for $h_j>0$ gives
$h_j V_j\le(h_j+\delta)U_j$, which also holds trivially for $h_j=0$.
Consequently $G_y>0$ forces $h_y<\ell$. All sites in the tail set
$T\deq\{i : h_i > \ell\}$ therefore incur nonnegative losses $R_i\deq -G_i\ge 0$.
By the definition of~$\ell$, the excess cost of pairs inside~$T$ controls the
aggregate weighted gain across all gaining sites. Offsetting every gaining site
against the tail losses then reduces to a single \emph{truncated cost
inequality} (Lemma~\ref{lem:master}): for any $0\le h_i\le\min(d_{ox},d_{xi})$,
\[
  W_o(x,z)\sum_{i<j}\mu_i\mu_j W_o(i,j)\min(h_i,h_j)
  \le \!\left(\sum_i \mu_i W_o(x,i)\right)
       \left(\sum_i \mu_i W_o(z,i)\min(\delta,h_i)\right).
\]
Integrating this bound over nested threshold subsets of~$T$---separately for
short deviations ($\delta\le h_y$) and long deviations ($\delta > h_y$, where
we shift the reference point to~$y$)---closes the gain--loss balance.

\paragraph{2.\ Scale-invariant normalization and three regimes.}
To prove Lemma~\ref{lem:master} (Appendix~\ref{sec:truncated}), translate the
host~$o$ to the origin. If $x=0$ or $z=0$, the left side vanishes. Otherwise
omit the sites at the origin and absorb the factors $\norm{i}$ into the
masses $\mu_i$. The pair weight $W_o(j,k)$ becomes the scale-invariant kernel
$\mathcal{H}(j,k)\deq\min\bigl(1,\mathcal{H}_0(j,k)\bigr)$, where
\[
  \mathcal{H}_0(j,k) \deq 2(1 - e^{-L_{jk}}),
  \qquad
  L_{jk} \deq 2\operatorname{arsinh}\!\left(\frac{d_{jk}}{2\sqrt{\norm{j}\norm{k}}}\right).
\]
Averaging the triangle bounds before and after inversion in the unit sphere
gives $L_{jk}\le L_{jp}+L_{pk}$, which endows $\mathcal{H}$ with the
sharpened triangle inequality
$\mathcal{H}(j,k)\le\mathcal{H}(j,p)+\mathcal{H}(p,k)-\tfrac{1}{2}\mathcal{H}(j,p)\mathcal{H}(p,k)$.
Rescaling so that $\norm{x}=1$ and splitting the sites around the truncation
threshold~$\delta$ into an \emph{interior} $I\deq\{i:h_i\le\delta\}$ and an
\emph{exterior} $O\deq\{i:h_i>\delta\}$, we analyze $I\times O$, $I\times I$,
and $O\times O$ separately. Cross pairs in $I\times O$ follow pointwise from
the sharpened triangle inequality and Ptolemy's inequality for $\mathcal{H}_0$.
On $I\times I$ and $O\times O$, we use positive quadratic terms from other
pairs to absorb local violations of the pointwise comparison.

\paragraph{3.\ Interior pairs: Euclidean embedding and Gram-kernel slack.}
On $I\times I$, expressing $\min(h_i,h_j)$ as a layer-cake integral reduces
Lemma~\ref{lem:master} to an \emph{Averaged Ptolemy inequality}
(Lemma~\ref{lem:average}, proved in Appendix~\ref{sec:average}):
\[
  \mathcal{H}(x,z)\sum_{i<j}\mu_i\mu_j \mathcal{H}(i,j)
  \le \!\left(\sum_i \mu_i\mathcal{H}(x,i)\right)
       \left(\sum_j \mu_j\mathcal{H}(z,j)\right).
\]
The key geometric fact (Lemma~\ref{lem:uncap}) is that the \emph{uncapped}
weight $\mathcal{H}_0$ is itself a Euclidean metric: expanding
$1-\mathcal{H}_0^2/4$ in radial and angular coordinates and proving
a weighted log-convexity inequality for the radial quadratic forms via a differential
operator shows that $1-\mathcal{H}_0^2/4$ is positive semidefinite. Thus
$\mathcal{H}_0$ embeds isometrically into Euclidean space and obeys Ptolemy's
inequality pointwise. After capping at~$1$, this argument alone does not cover
pairs linking an uncapped site to a site where one incident weight hits~$1$.
To recover the inequality in aggregate, we quantify the quadratic slack in sums
of Euclidean triangle inequalities using the positive semidefinite Gram kernel
$J_{ij}\deq r_i r_j/(r_i+r_j+d_{ij})$ (Lemma~\ref{lem:radial}). Inverting the
Euclidean realization of $\mathcal{H}_0$ extracts nonnegative quadratic slack
within each region, and completing the square absorbs every negative cross
term.

\paragraph{4.\ Exterior pairs: spherical inversion and analytic reduction.}
On $O\times O$ (Lemma~\ref{lem:exterior}, proved in Appendix~\ref{sec:exterior}),
truncation pins every multiplier on the right-hand side at~$\delta$ while pairs
on the left carry $\min(h_i,h_j)>\delta$, so the positive diagonal terms on the
right must compensate for the excess. After discarding sites whose weight to~$z$
is capped, we invert around~$z$ to construct single-site vectors whose pairwise
inner products peel off as an explicitly nonnegative integral of squared norms.
The remaining comparison uses the fact that the shifted term $e_i$ is
nonnegative for $c_i<1/2$ in the notation of Appendix~\ref{sec:exterior}.
For capped sites, concavity in a single scalar parameter at a fixed common
ratio lower bound~$\rho$ reduces the claim to two boundary configurations,
which are then settled analytically by
splitting at $\rho=3/8$ and applying a single tangent bound with quadratic
remainder.

\medskip
\noindent Setting $w_j=1$ for all~$j$ in Theorem~\ref{thm:fixed} and averaging
over the uniform host establishes the strategyproofness part of
Theorem~\ref{thm:uniform}.

\subsection{Approximation ratio}\label{sec:uniform-cost}

Assume there are at least four distinct reported sites (otherwise $H$ incurs
zero cost). Fix an optimal $3$-facility solution and assign each site to a
nearest optimal center; such an optimal solution exists by compactness after
projecting centers onto a sufficiently large closed ball containing the
reports. Write $i\sim j$ if labels $i$ and~$j$ are assigned to the same optimal
center. For each optimal cluster~$A$, let $a_A\deq\mu(A)$ be its mass, let
$c_i$ be the distance from~$i$ to its assigned center, and set
$C_A\deq\int_{i\in A}c_i$.

\paragraph{Symmetrized charging scheme.}
Fix a host~$j$ and consider the conditional expected mean cost given~$j$. Draw
an ordered pair of candidate facility locations $(h,k)$ with density
proportional to $W_j(h,k)$, together with an independent client~$i$ from~$\mu$.
The total weight of ordered pairs is $2Q_j$, where
\[
  Q_j \deq \tfrac{1}{2}\int_{h,k} W_j(h,k),
\]
so the conditional expected mean cost given~$j$ is
$\frac{1}{2Q_j}\int_{i,h,k} m_i W_j(h,k)$; here, for any quadruple $(j,i,h,k)$,
we write $m_v$ for the distance from slot $v\in\{i,h,k\}$ to the nearest of the
other three points in $(j,i,h,k)$. Following
\citet[Sections~5.1--5.2]{AMS2026}, we symmetrize over which of the three
nonhost slots acts as the client: define
\[
  B^j \deq m_i W_j(h,k) + m_h W_j(i,k) + m_k W_j(i,h).
\]
By symmetry, all three terms have the same integral over $(i,h,k)$, so the
conditional expected mean cost given~$j$ equals
$\frac{1}{6Q_j}\int_{i,h,k} B^j$.

\paragraph{Two local bounds.}
Abbreviate $W\deq W_j(h,k)$. We claim that for all positions of the four
points $(j,i,h,k)$,
\begin{equation}\label{eq:local-cost}
 B^j\le 3d_{ij}W,\qquad B^j\le 5d_{ih}W.
\end{equation}
The first bound will be invoked when $i$ shares an optimal center with the
host~$j$, and the second when $i$ and~$h$ share an optimal center away from~$j$.

To prove \eqref{eq:local-cost}, we first sandwich $W_j(h,k)$ between one and
two times the product of the two shortest sides of the triangle $(j,h,k)$.
Writing $(r,s,t)\deq(d_{jh},d_{jk},d_{hk})$, we have
\begin{equation}\label{eq:weight}
  s\min(r,t) \le W_j(h,k) \le \min(rs, 2rt, 2st).
\end{equation}
Indeed, for $rs>0$ the discounted branch of \eqref{eq:rule} equals
$4rst/(\sqrt{4rs+t^2}+t)$. By the triangle inequality $s\le r+t$, we have
$4rs+t^2\le 4r(r+t)+t^2=(2r+t)^2$, so $\sqrt{4rs+t^2}+t\le 2(r+t)$, which gives
the lower bound $2rst/(r+t)\ge s\min(r,t)$ for the discounted branch; the
product branch satisfies $rs\ge s\min(r,t)$ trivially. In the reverse
direction, $r\ge s-t$ implies $4rs+t^2\ge 4s(s-t)+t^2=(2s-t)^2$, so
$\sqrt{4rs+t^2}+t\ge 2s$, bounding the discounted branch above by $2rt$.
Symmetry between $r$ and~$s$ yields the upper bound $2st$, while
$W_j(h,k)\le rs$ holds by definition.

Now we verify \eqref{eq:local-cost}. For the first inequality, each of the
three terms in $B^j$ is at most $d_{ij}W$: this is immediate for $m_i W$, while
for the second term \eqref{eq:weight} gives
\[
 m_h W_j(i,k)\le \min(d_{jh},d_{hk})\,d_{ij}d_{jk}\le d_{ij}W,
\]
and swapping $h$ and~$k$ handles the third term.

For the second inequality in \eqref{eq:local-cost}, we may assume all four
sites are distinct, as otherwise $B^j=0$. Set $x\deq d_{ih}$ and
$v\deq\min(d_{jh},d_{hk})$. The first term $m_i W$ is at most $xW$. For the
second term, applying the endpoint-sensitivity bound of Lemma~\ref{lem:endpoint}
to move $h$ to~$i$ with $j,k$ fixed yields
\[
 m_h W_j(i,k)\le\min(x,v)(1+x/v)W\le 2xW.
\]
For the third term, applying \eqref{eq:weight} twice gives
\[
 m_k W_j(i,h)
 \le 2x\,d_{jh}\min(d_{jk},d_{hk})\le 2xW.
\]
Summing the three bounds gives the factor $1+2+2=5$.

\paragraph{Averaging over the host.}
For each nonhost slot~$i$, define the local charge
\[
 b_j(i) \deq
 \begin{cases}
  3d_{ij},&i\sim j,\\
  5c_i,&i\not\sim j.
 \end{cases}
\]
We claim that for every quadruple $(j,i,h,k)$,
\[
 B^j\le b_j(i)W_j(h,k)+b_j(h)W_j(i,k)+b_j(k)W_j(i,h).
\]
By the pigeonhole principle, among the four points $(j,i,h,k)$ assigned to at
most three optimal centers, at least two share a center. If any of $i,h,k$
shares a center with the host~$j$, the first inequality in
\eqref{eq:local-cost} shows that the corresponding summand on the right
alone is at least $B^j$.
Otherwise, two of the nonhost slots share one of the remaining two centers, say
$i\sim h$. Applying the second inequality in \eqref{eq:local-cost} in both
orders and using $d_{ih}\le c_i+c_h$ gives
\[
 B^j\le 5d_{ih}\min\{W_j(h,k),W_j(i,k)\}
 \le 5c_iW_j(h,k)+5c_hW_j(i,k).
\]
Integrating this bound over $(i,h,k)$ and dividing by $6Q_j$ bounds the
conditional expected mean cost given~$j$ by $\int_i b_j(i)$, because each
opposite pair weight integrates to $2Q_j$. Finally, averaging over the uniform
host~$j$ bounds the expected mean cost $H_I$ by
\[
 H_I \le \sum_A\left(3\int_{i,j\in A}d_{ij}+5(1-a_A)C_A\right)
 \le \sum_A\bigl(6a_A+5(1-a_A)\bigr)C_A\le 6C_I,
\]
where the middle step uses $d_{ij}\le c_i+c_j$ within each cluster~$A$.

\subsection{A tight instance on the line}\label{sec:tight}

To see that the factor of~$6$ is tight even on the line, consider $N+3$ agents
placed at four sites: $N$ agents at~$0$ and one agent at each of
$\varepsilon$, $-1$, and $1+\varepsilon$, where $\varepsilon=N^{-2}$ and
$N\ge 2$ (Figure~\ref{fig:weight-and-tight}(b)). Opening facilities at
$\{-1,0,1+\varepsilon\}$ incurs total cost~$\varepsilon$, which is optimal
because with four sites and three facilities at least two sites must share a
facility and pay at least their separation.

Condition on the host being one of the two central sites, $0$ or~$\varepsilon$,
and let $m\in\{1,N\}$ denote the number of agents at the \emph{other} central
site. Because the geometry is invariant under reflection $x\mapsto \varepsilon-x$,
both central hosts face the same multiset of distances
$\{1, \varepsilon, 1+\varepsilon\}$ to the other three sites. Since
$\varepsilon=N^{-2}\le 1/4$, every pair of distinct nonhost sites satisfies
$rs\le 2t^2$, so the product branch of \eqref{eq:rule} applies to all three
nonhost pairs:
\begin{itemize}[leftmargin=2em,itemsep=2pt,topsep=4pt]
  \item the outer pair $\{-1,1+\varepsilon\}$ has weight $1+\varepsilon$ and
        leaves the $m$ agents at the other central site at distance~$\varepsilon$
        (total cost $m\varepsilon$);
  \item the two pairs joining the other central site to $-1$ or $1+\varepsilon$
        have aggregate weights $m\varepsilon$ and $m\varepsilon(1+\varepsilon)$,
        and each leaves one outer agent at distance~$1$ (total cost~$1$).
\end{itemize}
Hence the conditional expected \emph{total} cost given this central host is
\[
  T_m \deq \frac{m\varepsilon(1+\varepsilon) + m\varepsilon + m\varepsilon(1+\varepsilon)}
             {1+\varepsilon + m\varepsilon + m\varepsilon(1+\varepsilon)}
      = \frac{m\varepsilon(3+2\varepsilon)}{1+\varepsilon+m\varepsilon(2+\varepsilon)}.
\]
As $N\to\infty$ (so $\varepsilon=N^{-2}\to 0$ and $N\varepsilon=N^{-1}\to 0$),
the contributions of the heavy host~$0$ ($m=1$) and the rare host~$\varepsilon$
($m=N$) to the approximation ratio satisfy
\begin{equation}\label{eq:rare-host}
  \frac{N}{N+3}\cdot\frac{T_1}{\varepsilon} \longrightarrow 3,
  \qquad
  \frac{1}{N+3}\cdot\frac{T_N}{\varepsilon} \longrightarrow 3.
\end{equation}
Combined with the upper bound $H_I\le 6C_I$, this completes the proof of
Theorem~\ref{thm:uniform}. Although the single agent at~$\varepsilon$ is chosen
as host with vanishing probability $1/(N+3)$, the conditional expected total
costs satisfy $T_N/T_1\sim N$, so this event accounts for half the limiting ratio.

\section{Discussion and open problems}

\paragraph{Breaking the $6$-approximation barrier via mixed host selection.}
In our tight example for the uniform-host mechanism~$H$, half of the
approximation ratio of~$6$ comes from selecting the rare site~$\varepsilon$ as
host: although chosen with probability only~$1/(N+3)$, its conditional social cost
scales by a factor of~$N$. A natural question is whether one can beat~$6$ by
downweighting isolated hosts while retaining the exact same pair lottery
$W_h(j,k)$.

In a companion manuscript we show that this is possible in all Euclidean
dimensions.\footnote{The complete, self-contained manuscript is available at \scriptsize\urlstyle{same}\url{https://github.com/jianhao-jia/Three-Facilities-in-Euclidean-Space}.}
The mixture $M_\lambda$ ($0\le\lambda\le 1$) uses the same rule
as $H$ for at most three distinct sites. Otherwise it selects the host
uniformly among agents with probability $1-\lambda$. With probability
$\lambda$ it samples three ordered slots $(i,j,k)$ independently and uniformly
from the agents with replacement. For positive perimeter, the first slot is
chosen as host with probability $d_{jk}/(d_{ij}+d_{ik}+d_{jk})$, and the other
two by cyclic permutation. Probabilities add for repeated reports. For zero
perimeter, choose a slot uniformly.
In either case, given the host~$h$, draw a fresh pair from the full profile
using~\eqref{eq:rule}.

This triangle-based rule suppresses isolated hosts, but its dependence on reports
requires a separate incentive analysis. The mixture is strategyproof in
expectation for all $\lambda\in[0,5/11]$ and achieves a ratio strictly below
$1013/200=5.065$ at $\lambda=5/11$.
The pure rule $P=M_1$ has ratio~$5$, whereas four-site lower bounds give a
ratio strictly above~$5$ for every $\lambda<1$. Over all population sizes and
dimensions, the optimal strategyproof ratio in this family lies in $[5,5.065)$
and is attained at some $\lambda>0.4236$. Determining the
largest feasible~$\lambda$, the exact optimal ratio within this family, and
whether the pure rule~$P$ is strategyproof remain open.

\paragraph{Further open directions.}
Three broader questions remain open beyond our pair-lottery framework:
\begin{itemize}[leftmargin=2em,itemsep=2pt,topsep=4pt]
  \item \emph{Beyond Euclidean space.} Our strategyproofness analysis relies
  essentially on Euclidean geometry---spherical inversion, Ptolemy's inequality,
  and the Euclidean embedding of~$\mathcal{H}_0$. Can one achieve a
  strategyproof approximation with a constant independent of~$n$ for $k=3$
  in general metric spaces, or even in $\ell_p^d$ for fixed $d\ge2$ and
  $1\le p\le\infty$, $p\ne2$?
  \item \emph{Universal lower bounds for $k=3$.} Our lower bounds apply to the
  mechanisms $H$ and~$M_\lambda$ rather than to all randomized strategyproof
  mechanisms; pinning down the best possible constant for three facilities in
  $\R^d$ (or even on~$\R$) is still open.
  \item \emph{Four or more facilities.} For each fixed $k\ge4$, can one obtain
  a strategyproof mechanism with a constant approximation ratio independent
  of~$n$ even on the real line?
\end{itemize}

\section*{AI disclosure}
The mechanism, its analysis, and the proofs in this paper were generated
through iterative interaction with generative AI tools, which also assisted
with drafting and editing the text. The authors independently checked and
proofread all arguments, calculations, and claims in the manuscript and take
full responsibility for the content and accuracy of the paper.
\begingroup
\small
\setlength{\bibsep}{4.5pt}
\raggedright

\endgroup

\clearpage
\appendix
\section{The pair lottery at a fixed host}\label{sec:fixed}

In this appendix we prove Theorem~\ref{thm:fixed} for a fixed host~$o$ and
arbitrary positive, report-independent agent weights.

Fix the deviating agent's true location~$x$ and an alternative report $z\ne x$.
After setting this agent aside, let $\mu_j$ be the total weight of the remaining
agents reporting site~$j$. Leave the deviation distance $\delta\deq d_{xz}$
unscaled, and abbreviate
\[
  h_j \deq \min(d_{ox}, d_{xj}),
  \qquad
  b_j \deq \min(\delta, h_j),
  \qquad
  U_j \deq W_o(x,j),
  \qquad
  V_j \deq W_o(z,j).
\]
Suppose that the total pair weight among the remaining agents,
$Q \deq \tfrac{1}{2}\sum_{j,k}\mu_j\mu_k W_o(j,k)$, is positive, and let $\ell$
be the expected cost at~$x$ induced by those pairs alone. A pair $\{j,k\}$
serves~$x$ at cost $\min(h_j,h_k)$, whereas a pair $\{z,j\}$ serves~$x$ at cost
$b_j$. We will show that
\begin{equation}\label{eq:gain}
  \sum_j \mu_j G_j\le0,\qquad
  G_j\deq(\ell-b_j)V_j-\ell U_j .
\end{equation}

Let us first check that \eqref{eq:gain} implies strategyproofness for a
deviating agent of \emph{any} finite positive weight $a>0$. Set $U\deq\sum_j \mu_j U_j$,
$V\deq\sum_j \mu_j V_j$, and $J\deq\sum_j \mu_j b_j V_j$. Reporting truthfully
at~$x$ adds $aU$ to the denominator and~$0$ to the cost numerator (since any
pair containing~$x$ gives zero cost), whereas reporting~$z$ adds $aV$ to the
denominator and $aJ$ to the numerator. The agent's expected costs at~$x$ under
reports~$x$ and~$z$ are therefore
\[
  \frac{\ell Q}{Q + aU}
  \qquad\text{and}\qquad
  \frac{\ell Q + aJ}{Q + aV},
\]
respectively. Cross-multiplying shows that the cost of reporting~$z$ minus that
of reporting~$x$ has the same sign as
\[
  aQ\bigl[J + \ell(U - V)\bigr] + a^2 UJ
  = -aQ\sum_j\mu_j G_j+a^2 UJ\ge0
\]
whenever \eqref{eq:gain} holds (since $U,J\ge 0$). If instead $Q=0$, then the
other agents occupy at most one nonhost site and truthful reporting incurs zero
cost. Thus \eqref{eq:gain} suffices to prove Theorem~\ref{thm:fixed}.

\subsection{Pairs that benefit from a deviation}

A site~$j$ can contribute a positive gain $G_j>0$ in \eqref{eq:gain} only when
$V_j > U_j$. To identify which sites can experience a large enough weight
increase, we bound the relative sensitivity of $W_o$ to moving one endpoint.

\begin{lemma}\label{lem:endpoint}
For any points $o,i,j,k$ with $j\notin\{o,k\}$,
\[
  W_o(i,k) \le W_o(j,k)\!\left(1 + \frac{d_{ij}}{\min(d_{oj},d_{jk})}\right).
\]
\end{lemma}

The bound is sharp. For $(o,j,k,i)=(0,1,3/4,5/4)$ we have
$W_o(j,k)=3/8$ and $W_o(i,k)=3/4$, giving equality.
We prove Lemma~\ref{lem:endpoint} in Appendix~\ref{sec:endpoint}. Returning to
\eqref{eq:gain}, if $\ell=0$ then every $G_j=-b_j V_j\le 0$ and there is
nothing to prove, so assume $\ell>0$. Applying Lemma~\ref{lem:endpoint} as the
endpoint moves from~$x$ to~$z$ gives $V_j \le U_j(1+\delta/h_j)$ whenever
$h_j>0$. If $b_j\ge\ell$, then $G_j=(\ell-b_j)V_j-\ell U_j\le 0$. If instead
$b_j=\delta<\ell$, then
\[
  G_j \le U_j\bigl[(\ell-\delta)(1+\delta/h_j) - \ell\bigr]
      = \delta U_j\Bigl(\frac{\ell-\delta}{h_j} - 1\Bigr)
      \le \delta U_j\Bigl(\frac{\ell}{h_j} - 1\Bigr).
\]
In the remaining case $b_j=h_j<\min(\delta,\ell)$, we already have $h_j<\ell$.
Thus a positive gain $G_j>0$ always forces $h_j<\ell$. Our goal is to
offset all such gains against the negative terms (losses) on the tail set
$T\deq\{i:h_i>\ell\}$.

By definition of the baseline expected cost~$\ell$, subtracting~$\ell$ from
every pair cost yields zero weighted sum:
$\sum_{i<j}\mu_i\mu_j W_o(i,j)(\min(h_i,h_j)-\ell)=0$. Only pairs with both
endpoints in~$T$ have positive excess $\min(h_i,h_j)-\ell>0$. On the negative
side, keeping only pairs that join a gaining site~$y$ (which satisfies
$h_y<\ell$, hence $y\notin T$) to a site $i\in T$ gives
\begin{equation}\label{eq:balance}
  B \deq \sum_{\substack{i<j\\ i,j\in T}} \mu_i\mu_j W_o(i,j)\bigl(\min(h_i,h_j)-\ell\bigr)
  \;\ge\; \sum_{y:\,G_y>0} \mu_y(\ell - h_y) p_y,
  \qquad
  p_y \deq \sum_{i\in T}\mu_i W_o(y,i).
\end{equation}
If no site has $G_y>0$, then \eqref{eq:gain} holds trivially. Otherwise fix a
gaining site~$y$ with $G_y>0$. Since $G_o=0$, we have $y\ne o$, and $Q>0$
ensures that $y$ has a nonhost partner at a distinct site; that pair has
positive weight and cost at most $h_y<\ell$, which forces $B>0$.

Because $h_y<\ell\le d_{ox}$ (the host facility always lies at distance
$d_{ox}$ from~$x$), we have $h_y=d_{xy}$; write $t\deq h_y<\ell$. Set
$A\deq G_y/(\ell-t)>0$ and $R_i\deq -G_i\ge 0$ for $i\in T$. To prove
\eqref{eq:gain}, it suffices to show for every gaining site~$y$ that
\begin{equation}\label{eq:center}
  AB \le p_y \sum_{i\in T} \mu_i R_i.
\end{equation}
Indeed, multiplying \eqref{eq:center} by $\mu_y(\ell-t)$, summing over all~$y$
with $G_y>0$, and applying \eqref{eq:balance} yields
$B\sum_{y:G_y>0}\mu_y G_y \le B\sum_{i\in T}\mu_i R_i$; canceling $B>0$
establishes \eqref{eq:gain}.

\subsection{Comparing the two sides of the balance}

To bound the pair sum~$B$ on the left of \eqref{eq:center} by a product of
single-site sums, we use the following truncated cost inequality. Allowing
general upper bounds $h_i\le\min(d_{ox},d_{xi})$ lets us shift the reference
point from~$x$ to~$y$ in Case~2 below.

\begin{lemma}\label{lem:master}
For any points $o,x,z$, any numbers $0\le h_i\le\min(d_{ox},d_{xi})$,
$\delta\deq d_{xz}$, and any nonnegative site masses $\mu_i$,
\begin{equation}\label{eq:master}
  W_o(x,z)\sum_{i<j}\mu_i\mu_j W_o(i,j)\min(h_i,h_j)
  \le \!\left(\sum_i \mu_i W_o(x,i)\right)
       \left(\sum_i \mu_i W_o(z,i)\min(\delta,h_i)\right).
\end{equation}
\end{lemma}

We prove Lemma~\ref{lem:master} in Appendix~\ref{sec:truncated} (using
Appendices~\ref{sec:average} and~\ref{sec:exterior}). Assuming
Lemma~\ref{lem:master}, we establish \eqref{eq:center} by integrating
\eqref{eq:master} over nested threshold subsets of~$T$, chosen so that each
pair with $h=\min(h_i,h_j)$ enters with total weight $h-\ell$.

\paragraph{Case 1: $\delta\le t$.}
Here $b_y=\delta$, and $b_i=\delta$ for every $i\in T$ (since
$h_i>\ell>t\ge\delta$). The bound $G_j\le \delta U_j(\ell/h_j - 1)$ derived
earlier yields
\[
  A = \frac{G_y}{\ell-t} \le \frac{\delta U_y}{t}
  \qquad\text{and}\qquad
  R_i = -G_i \ge \delta U_i\Bigl(1 - \frac{\ell}{h_i}\Bigr)
  \quad (i\in T).
\]
Apply \eqref{eq:master} with $(x,y)$ in place of $(x,z)$ (so $d_{xy}=t$),
restricted to the subset $\{i\in T : 1 - \ell/h_i > r\}$ for $r\in(0,1)$. In
the second factor on the right-hand side, $\min(t,h_i)=t$, so that factor is at
most $t p_y$. Integrating over $0<r<1$, each pair $\{i,j\}\subset T$ with
$h=\min(h_i,h_j)$ appears on an interval of length $1-\ell/h$, contributing
$h(1-\ell/h)=h-\ell$ on the left and yielding
\[
  U_y B \le t p_y \sum_{i\in T} \mu_i U_i\Bigl(1 - \frac{\ell}{h_i}\Bigr).
\]
Multiplying by $\delta/t$ gives $AB \le p_y\sum_{i\in T}\mu_i R_i$, which
proves \eqref{eq:center}.

\paragraph{Case 2: $t<\delta$.}
Here $b_y = t$, so $G_y = (\ell-t)V_y - \ell U_y > 0$ and
$A = V_y - \frac{\ell}{\ell-t}U_y > 0$. Apply \eqref{eq:master} with $(y,z)$
in place of $(x,z)$ and with the shifted service distances $\tilde h_i\deq h_i-t$
(admissible because $d_{xy}=t$ implies $h_i-t\le\min(d_{oy},d_{yi})$ by the
triangle inequality). Restrict to the nested subsets
$\{i\in T : (h_i-\ell)/(h_i-t) > r\}$ for $r\in(0,1)$. Since
$(h-\ell)/(h-t)=1-(\ell-t)/(h-t)$ increases with~$h$, each pair with
$h=\min(h_i,h_j)$ appears on an interval of length $(h-\ell)/(h-t)$,
contributing $(h-t)\cdot\frac{h-\ell}{h-t}=h-\ell$ on the left. Bounding the
first factor on the right by~$p_y$ and integrating over $0<r<1$ gives
\[
  V_y B \le p_y \sum_{i\in T} \mu_i V_i\,
    \frac{h_i-\ell}{h_i-t}\min(d_{yz}, h_i-t).
\]
Multiply both sides by $A/V_y\le1$. Leaving $p_y$ outside the sum, we bound
each resulting summand by $\mu_i R_i$.
\begin{itemize}[leftmargin=2em,itemsep=2pt,topsep=4pt]
  \item If $h_i\le\delta$, then $b_i=h_i$, so
        $R_i = (h_i-\ell)V_i + \ell U_i \ge (h_i-\ell)V_i$, while the
        coefficient of $\mu_i V_i$ in that summand is at most
        $\frac{A}{V_y}\cdot\frac{h_i-\ell}{h_i-t}(h_i-t) \le h_i-\ell$.
  \item If $h_i>\delta$, write $h\deq h_i$; then $b_i=\delta$. Applying
        Lemma~\ref{lem:endpoint} from $x$ to~$z$ gives
        $U_i\ge V_i h/(h+\delta)$ and, for $t>0$, $U_y/V_y\ge t/(t+\delta)$.
        The latter also holds at $t=0$ since $U_y=0<V_y$.
        Together with $d_{yz}\le t+\delta$, these bounds yield
        \[
          \frac{A d_{yz}}{V_y}
          \le (t+\delta)\!\left(1 - \frac{\ell}{\ell-t}\cdot\frac{t}{t+\delta}\right)
          = \delta - \frac{t^2}{\ell-t},
          \qquad
          R_i \ge V_i\delta\!\left(1 - \frac{\ell}{h+\delta}\right).
        \]
        It remains to verify
        \[
          \frac{h-\ell}{h-t}\!\left(\delta - \frac{t^2}{\ell-t}\right)
          \le \delta\!\left(1 - \frac{\ell}{h+\delta}\right).
        \]
        Multiplying by the positive factor
        $\frac{(h+\delta)(h-t)}{\delta(h-\ell)}$ and simplifying turns this
        into
        \[
          t \le \frac{\delta(\ell-t)}{h-\ell}
                + \frac{t^2(h+\delta)}{\delta(\ell-t)}.
        \]
        By AM--GM, the right-hand side is at least twice the square root of the
        product $t^2(h+\delta)/(h-\ell) \ge t^2$, hence at least $2t\ge t$.
\end{itemize}
This proves \eqref{eq:center} in both cases and completes Theorem~\ref{thm:fixed},
modulo Lemmas~\ref{lem:endpoint} and~\ref{lem:master}.

\subsection{Moving one endpoint}\label{sec:endpoint}

\begin{proof}[Proof of Lemma~\ref{lem:endpoint}]
Translate~$o$ to the origin and rescale so that $\norm{j}=1$. Write
$s\deq\norm{k}$, $v\deq d_{jk}>0$, and $d\deq d_{ij}$ (assuming $d>0$, as
$d=0$ is trivial). If $W_o(j,k)$ is given by the product branch, $W_o(j,k)=s$,
then the triangle inequality $\norm{i}\le 1+d$ immediately gives
$W_o(i,k)\le (1+d)s = W_o(j,k)(1+d) \le W_o(j,k)(1+d/\min(1,v))$.

Suppose therefore that the discounted branch applies, so $s>2v^2$. Introduce
\[
  \ell \deq \frac{\sqrt{4s+v^2}-v}{2},
  \qquad
  t \deq \ell + v.
\]
Then $s=\ell t$, $W_o(j,k)=2v\ell$, and $s>2v^2$ implies $v<\ell$. By the
triangle inequality $1-v\le s\le 1+v$: the upper bound $\ell(\ell+v)\le 1+v$
forces $\ell\le 1$ (hence $v<1$), while the lower bound $\ell(\ell+v)\ge 1-v$
forces $\ell\ge 1-v$ (for if $\ell<1-v$, then $\ell+v<1$ and
$\ell(\ell+v)<1-v$). Thus $1\le t<2$.

Since $v<1$, our target inequality is $W_o(i,k)\le 2\ell(v+d)$. The product
bound $W_o(i,k)\le(1+d)\ell t$ already settles the claim whenever
$t(1+d)\le 2(v+d)$. In the remaining case $t(1+d)>2(v+d)$, rearranging gives
\begin{equation}\label{eq:move-range}
  d \le \frac{\ell-v}{2-t} \le 1,
  \qquad
  y \deq \frac{1+d}{2} \le 1,
  \qquad
  v+d \le ty.
\end{equation}
Let $r\deq\norm{i}$, $p\deq d_{ik}$, and $u\deq t-1\in[0,1)$. If $p=0$ then
$W_o(i,k)=0$. Otherwise, the discounted branch of $W_o(i,k)$ is at most
$2\ell(v+d)$ if and only if
\[
  \sqrt{4rs+p^2} \le p + \frac{2\ell(v+d)}{p}.
\]
Squaring both sides, substituting $s=\ell t$, and dividing by $4\ell$ yields
the equivalent inequality
\begin{equation}\label{eq:move-target}
  t(1+d-r) + \ell\!\left(\frac{(v+d)^2}{p^2} - 1\right) \ge ud.
\end{equation}
Since $r\le 1+d$ and $p\le v+d$, both terms on the left are nonnegative, which
immediately settles the case $u=0$.

Assume now that $u>0$. Geometrically, $r$ and $p$ cannot simultaneously
attain their triangle upper bounds $1+d$ and $v+d$ unless the unit directions
$j$ and $e\deq(j-k)/v$ align. Setting the unit vector $n\deq(i-j)/d$ and
expanding $r^2=\norm{j+dn}^2=1+2d\ip{n}{j}+d^2$ and
$p^2=\norm{ve+dn}^2=v^2+2vd\ip{n}{e}+d^2$ gives the exact identities
\[
  1 + d - r = \frac{2d(1-\ip{n}{j})}{1+d+r},
  \qquad
  (v+d)^2 - p^2 = 2vd(1-\ip{n}{e}).
\]
Using $1+d+r\le 2(1+d)=4y$ and $p\le v+d\le ty$ from \eqref{eq:move-range},
the left-hand side of \eqref{eq:move-target} is at least
\[
  d\bigl(A + B - \ip{n}{Aj + Be}\bigr),
  \qquad\text{where}\quad
  A \deq \frac{t}{2y},
  \quad
  B \deq \frac{2v\ell}{(ty)^2}.
\]
Since $\norm{n}=1$, it suffices to show $\norm{Aj+Be}\le A+B-u$. Notice that
$A\ge t/2\ge u$ (as $y\le 1$ and $t=1+u<2$), so $A+B-u>0$. Squaring both sides
reduces the claim to
\[
  2AB(1-\ip{j}{e}) \ge 2u(A+B) - u^2.
\]
From $k=j-ve$ we have $s^2=\norm{j-ve}^2=1-2v\ip{j}{e}+v^2$, whence
\[
  2v(1-\ip{j}{e}) = s^2 - (1-v)^2 = (s-1+v)(s+1-v) = u(1+\ell)(s+1-v),
\]
using $s-1+v = \ell(\ell+v)-1+v = (\ell+1)(\ell+v-1) = u(1+\ell)$.
Substituting $A,B$ and $2v(1-\ip{j}{e})$ into $2AB(1-\ip{j}{e})\ge 2u(A+B)-u^2$
and canceling the common factor $u>0$ reduces our goal to
\[
  (1+\ell)(s+1-v) \ge \frac{4yv}{t} + \frac{ty^2(t-uy)}{\ell}.
\]
The third inequality in \eqref{eq:move-range}, $v+d\le ty$, reads
$(t-\ell)+(2y-1)\le ty$, or $\ell\ge y+u(1-y)$. Hence
$u(1-\ell)\le u(1-y)\le\ell-y$, so $s+1-v = 2\ell - u(1-\ell) \ge 2y$;
likewise $y(t-uy) = y + uy(1-y) \le \ell$. The left-hand side minus the
right-hand side is therefore at least
\[
  2y(1+\ell) - \frac{4yv}{t} - ty
  = y\Bigl(2 + 2\ell - t - \frac{4v}{t}\Bigr)
  = y(2+t)\!\left(1 - \frac{2v}{t}\right) \ge 0,
\]
since $t=\ell+v\ge 2v$. This proves Lemma~\ref{lem:endpoint}.
\end{proof}

\subsection{Proof of the truncated cost inequality}\label{sec:truncated}

We now prove Lemma~\ref{lem:master}, deferring two auxiliary lemmas to
Appendices~\ref{sec:average} and~\ref{sec:exterior}.

Translate the host~$o$ to the origin. If $x=z$, $x=0$, or $z=0$, then the
left-hand side of \eqref{eq:master} vanishes. Omit all sites at the origin
(which contribute nothing to either side), divide both sides by
$\norm{x}\norm{z}$, and absorb the radial factors into the masses by replacing
$\mu_i$ with $\mu_i\norm{i}$. The pair weights in \eqref{eq:master} then become
the scale-invariant normalized weights
$\mathcal{H}(j,k)\deq W_o(j,k)/(\norm{j}\norm{k})$. Writing $r\deq\norm{j}$,
$s\deq\norm{k}$, and $t\deq d_{jk}$, rationalizing \eqref{eq:rule} expresses
$\mathcal{H}$ in terms of a hyperbolic-type distance $L_{jk}$:
\begin{equation}\label{eq:discount}
  L_{jk} \deq 2\operatorname{arsinh}\!\left(\frac{t}{2\sqrt{rs}}\right),
  \qquad
  \mathcal{H}_0(j,k) \deq 2(1-e^{-L_{jk}}) = \frac{4t}{\sqrt{4rs+t^2}+t},
  \qquad
  \mathcal{H} = \min(1,\mathcal{H}_0).
\end{equation}

\paragraph{Basic bounds and triangle inequality for $\mathcal{H}$.}
Rescale coordinates so that $\norm{x}=1$, scaling the numbers $h_i$ by the same
factor. For $b\deq\min(1,d_{xj})$, we have
\begin{equation}\label{eq:h-bounds}
  \frac{2b}{1+b} \le \mathcal{H}(x,j) \le 2b.
\end{equation}
Indeed, at $r=1$ the triangle inequalities $\lvert 1-s\rvert\le t$ and
$s\le 1+t$ give $(1+s)^2 = 4s + (1-s)^2 \le 4s+t^2 \le 4(1+t)+t^2 = (2+t)^2$,
so $1+s\le\sqrt{4s+t^2}\le 2+t$. Using $s+t\ge 1$ yields
$2\le\sqrt{4s+t^2}+t\le 2(1+t)$, whence $2t/(1+t)\le\mathcal{H}_0(x,j)\le 2t$,
and capping at~$1$ gives \eqref{eq:h-bounds}.

For pairs crossing the threshold~$\delta$, we also need the sharpened triangle
inequality
\begin{equation}\label{eq:strong-triangle}
  \mathcal{H}(j,k)
  \le \mathcal{H}(j,p) + \mathcal{H}(p,k)
      - \tfrac{1}{2}\mathcal{H}(j,p)\mathcal{H}(p,k).
\end{equation}
To prove \eqref{eq:strong-triangle}, write
$w_{jk}\deq t/\sqrt{rs}=2\sinh(L_{jk}/2)$. From $t\ge\lvert r-s\rvert$ we get
$w_{jk}\ge\lvert\sqrt{r/s}-\sqrt{s/r}\rvert=2\sinh(\tfrac{1}{2}\lvert\log(r/s)\rvert)$,
so $L_{jk}\ge\lvert\log(r/s)\rvert$. Dividing the Euclidean triangle inequality
$d_{jk}\le d_{jp}+d_{pk}$ by $\sqrt{rs}$ gives
\[
  w_{jk} \le w_{jp}\sqrt{\norm{p}/s} + w_{pk}\sqrt{\norm{p}/r}.
\]
Inversion $v\mapsto v/\norm{v}^2$ in the unit sphere preserves~$w$
(since $\norm{\tilde j-\tilde k}/\sqrt{\norm{\tilde j}\norm{\tilde k}} = d_{jk}/\sqrt{rs}$)
and reciprocates all radii, giving the dual bound with $\sqrt{s/\norm{p}}$ and
$\sqrt{r/\norm{p}}$. Averaging the two bounds and using
$\lvert\log(\norm{p}/s)\rvert\le L_{pk}$ and
$\lvert\log(\norm{p}/r)\rvert\le L_{jp}$ yields
\[
  w_{jk}
  \le w_{jp}\cosh\!\left(\tfrac{1}{2}\log(\norm{p}/s)\right)
      + w_{pk}\cosh\!\left(\tfrac{1}{2}\log(\norm{p}/r)\right)
  \le 2\sinh\!\left(\frac{L_{jp}+L_{pk}}{2}\right),
\]
by the addition identity
$\sinh\alpha\cosh\beta+\sinh\beta\cosh\alpha=\sinh(\alpha+\beta)$. Thus
$L_{jk}\le L_{jp}+L_{pk}$. Exponentiating
$e^{-L_{jk}}\ge e^{-L_{jp}}e^{-L_{pk}}$ and substituting
$e^{-L}=1-\mathcal{H}_0/2$ yields \eqref{eq:strong-triangle} for
$\mathcal{H}_0$. After capping at~$1$, if either $\mathcal{H}(j,p)=1$ or
$\mathcal{H}(p,k)=1$, then the right-hand side of \eqref{eq:strong-triangle} is
at least~$1\ge\mathcal{H}(j,k)$.

\paragraph{Splitting into interior, exterior, and cross pairs.}
Omit sites with $h_i=0$ (which contribute only to the right-hand side). Write
$K\deq\mathcal{H}(x,z)$, $c_i\deq\mathcal{H}(x,i)$, $D_i\deq\mathcal{H}(z,i)$, and
$H_{ij}\deq\mathcal{H}(i,j)$. Our goal \eqref{eq:master} becomes
\[
  K\sum_{i<j} \mu_i\mu_j H_{ij}\min(h_i,h_j)
  \le \!\left(\sum_i \mu_i c_i\right)
       \left(\sum_j \mu_j D_j\min(\delta,h_j)\right).
\]
Because the truncation $\min(\delta,h_j)$ activates precisely at $h_j=\delta$,
we partition the sites into the \emph{interior} set $I\deq\{i:h_i\le\delta\}$
and the \emph{exterior} set $O\deq\{i:h_i>\delta\}$, and verify the inequality
separately on $I\times I$, $O\times O$, and $I\times O$.

\medskip
\noindent\emph{1. Interior pairs ($I\times I$).}
For $i,j\in I$, writing
$\min(h_i,h_j)=\int_0^\delta \mathbf{1}_{h_i>r}\mathbf{1}_{h_j>r}\,\dd r$
reduces the inequality to an unweighted Ptolemy comparison.

\begin{lemma}[Averaged Ptolemy inequality]\label{lem:average}
For any nonnegative masses $\mu_i$ on nonzero sites,
\[
  K\sum_{i<j}\mu_i\mu_j H_{ij}
  \le \!\left(\sum_i \mu_i c_i\right)\left(\sum_j \mu_j D_j\right).
\]
\end{lemma}

Applying Lemma~\ref{lem:average} on each superlevel set $\{i\in I:h_i>r\}$,
enlarging the first sum on the right to all of~$I$, and integrating over
$0<r<\delta$ yields
$K\sum_{i<j,\,i,j\in I}\mu_i\mu_j H_{ij}\min(h_i,h_j)\le(\sum_{i\in I}\mu_i c_i)(\sum_{j\in I}\mu_j D_j h_j)$,
settling $I\times I$. Lemma~\ref{lem:average} is proved in
Appendix~\ref{sec:average}.

\medskip
\noindent\emph{2. Exterior pairs ($O\times O$).}
Since $h_i\le 1$, the exterior set~$O$ is nonempty only when $\delta<1$. On
$O\times O$, truncation caps the multiplier on the right at~$\delta$ while
$\min(h_i,h_j)>\delta$ on the left; Lemma~\ref{lem:exterior} in
Appendix~\ref{sec:exterior} handles this regime directly.

\medskip
\noindent\emph{3. Cross pairs ($I\times O$).}
For $i\in I$ and $j\in O$, the left-hand side carries weight $K H_{ij} h_i$
per unit of pair mass $\mu_i\mu_j$, whereas the right-hand side contributes
$\delta c_i D_j + h_i c_j D_i$. Dividing by~$h_i$ and setting
$a_p \deq c_p\max(1,\delta/h_p)$, it suffices to prove pointwise that
$K H_{ij} \le a_i D_j + a_j D_i$.

We first claim that $a_p \ge K(1-D_p/2)$ for every site~$p$. If $c_p=1$, this
is immediate since $a_p\ge 1\ge K$. If $D_p=1$, then \eqref{eq:h-bounds} gives
$c_p\ge 2h_p/(1+h_p)$ (as $h_p\le\min(1,d_{xp})$); since $\delta<1$, we obtain
$a_p\ge 2\max(h_p,\delta)/(1+h_p)\ge 2\delta/(1+\delta)\ge\delta\ge K/2
= K(1-D_p/2)$ (using $K\le 2\delta$ from \eqref{eq:h-bounds}). Otherwise both
$c_p$ and $D_p$ are uncapped, and combining $h_p\le d_{xp}$ with
$L_{xz}-L_{xp}\ge -L_{zp}$ and $\norm{z}/\norm{p}\ge e^{-L_{zp}}$ yields
\[
  \frac{a_p}{K}
  \ge \frac{\delta c_p}{d_{xp}\mathcal{H}_0(x,z)}
  = \sqrt{\frac{\norm{z}}{\norm{p}}}\,e^{(L_{xz}-L_{xp})/2}
  \ge e^{-L_{zp}} = 1 - \frac{D_p}{2},
\]
where the identity uses
$\mathcal{H}_0(x,p)/d_{xp} = 2e^{-L_{xp}/2}/\sqrt{\norm{p}}$ (from
$2\sinh(L_{xp}/2)=d_{xp}/\sqrt{\norm{p}}$ and
$1-e^{-L}=2e^{-L/2}\sinh(L/2)$).

We now check $K H_{ij}\le a_i D_j + a_j D_i$ in three cases:
\begin{itemize}[leftmargin=2em,itemsep=2pt,topsep=4pt]
  \item If $D_i=1$ or $D_j=1$, then
        $a_i D_j + a_j D_i \ge K\bigl[(1-D_i/2)D_j + (1-D_j/2)D_i\bigr] \ge K \ge K H_{ij}$.
  \item If $a_i\ge 1$, then \eqref{eq:strong-triangle} gives
        $a_i D_j + a_j D_i \ge K\bigl[D_j + (1-D_j/2)D_i\bigr] \ge K H_{ij}$,
        and symmetrically if $a_j\ge 1$.
  \item Otherwise $a_i,a_j,D_i,D_j<1$, so all four incident weights
        $c_i,c_j,D_i,D_j$ are uncapped. By Lemma~\ref{lem:uncap}
        (Appendix~\ref{sec:average}), $\mathcal{H}_0$ satisfies Ptolemy's
        inequality, whence
        $K H_{ij} \le \mathcal{H}_0(x,z)\mathcal{H}_0(i,j) \le c_i D_j + c_j D_i \le a_i D_j + a_j D_i$.
\end{itemize}
Summing the three regimes $I\times I$, $O\times O$, and $I\times O$ proves
\eqref{eq:master} and completes Lemma~\ref{lem:master}.

\section{Accounting for the cap in the pair weights}\label{sec:average}

In this appendix we prove the Averaged Ptolemy inequality
(Lemma~\ref{lem:average}), along with the two Euclidean Gram-kernel estimates
(Lemmas~\ref{lem:uncap} and~\ref{lem:radial}) used in its proof.

In Lemma~\ref{lem:average}, rename $x$ as~$y$ so that $y$ and $z$ play
symmetric roles, and assume $y\ne z$ (as $y=z$ is immediate). Write
$K\deq\mathcal{H}(y,z)$, $P_i\deq\mathcal{H}(y,i)$, and
$D_i\deq\mathcal{H}(z,i)$. Symmetrizing over ordered pairs $(i,j)$ (where the
diagonal $i=j$ has $\mathcal{H}(i,i)=0$ and adds $2\mu_i^2 P_i D_i$) turns
Lemma~\ref{lem:average} into the quadratic-form inequality
\[
  \sum_{i,j}\mu_i\mu_j R_{ij} \ge 0,
  \qquad\text{where}\quad
  R_{ij} \deq P_i D_j + D_i P_j - K\mathcal{H}(i,j).
\]
We first set aside sites that are already nonnegative against every partner. If
$i\in\{y,z\}$, then $R_{ij}=0$ for all~$j$ (since $P_y=0, D_y=K$ gives
$K P_j - K P_j=0$, and similarly at~$z$). If $P_i=D_i=1$, then the triangle
inequality \eqref{eq:strong-triangle} through~$j$ gives
$P_j+D_j\ge K\ge K\mathcal{H}(i,j)$, so $R_{ij}\ge 0$ for all~$j$. Partition
the remaining nonzero sites according to which incident weight hits the
cap~$1$:
\[
  U \deq \{i : P_i, D_i\in(0,1)\},
  \qquad
  B_y \deq \{i : P_i = 1,\; 0 < D_i < 1\},
  \qquad
  B_z \deq \{i : D_i = 1,\; 0 < P_i < 1\}.
\]
For $i\in B_y$ and $j\in B_z$, we already have $P_i D_j = 1 \ge K\mathcal{H}(i,j)$,
so $R_{ij}\ge 0$.

As Step~1 below verifies, only cross pairs between $U$ and $B_y\cup B_z$ can have $R_{ij}<0$. Our
strategy is to absorb these losses using the nonnegative slack on pairs lying
within each of $U$, $B_y$, and $B_z$ (including their diagonals). Two Euclidean
geometric facts, proved in Appendix~\ref{sec:euclidean}, supply this slack.

\begin{lemma}\label{lem:uncap}
On every finite set of nonzero points in $\R^d$, the uncapped weight
$\mathcal{H}_0$ in \eqref{eq:discount} is a Euclidean metric (i.e., embeds
isometrically into Euclidean space) and therefore satisfies Ptolemy's
inequality.
\end{lemma}

Inverting the Euclidean realization of Lemma~\ref{lem:uncap} turns Ptolemy's
inequality on~$U$ into a triangle inequality. The next lemma quantifies the
quadratic slack in sums of Euclidean triangle inequalities.

\begin{lemma}\label{lem:radial}
For any Euclidean vectors $v_i$ of lengths $r_i\deq\norm{v_i}$ and nonnegative
masses $\mu_i\ge 0$, set $d_{ij}\deq\norm{v_i-v_j}$ and
$J_{ij}\deq r_i r_j/(r_i+r_j+d_{ij})$ (with $0/0=0$). Then the matrix $J=(J_{ij})$
is positive semidefinite and, with ordered double sums,
\begin{equation}\label{eq:radial}
  \sum_{i,j}\mu_i\mu_j\min(r_i,r_j)
  \le 4\sum_{i,j}\mu_i\mu_j J_{ij}
  \le 2\sum_{i,j}\mu_i\mu_j(r_i + r_j - d_{ij}).
\end{equation}
\end{lemma}

\paragraph{Step 1: Slack on pairs within $U$, $B_y$, and $B_z$.}
Take a Euclidean realization of $\mathcal{H}_0$ from Lemma~\ref{lem:uncap},
invert it about the image of~$y$, translate the image of~$z$ to the origin,
and scale by $\mathcal{H}_0(y,z)$. For $i,j\in U$, the resulting vectors have
radii $r_i = D_i/P_i$ and pairwise distances
$d_{ij} = \mathcal{H}_0(y,z)\mathcal{H}_0(i,j)/(P_i P_j)$. Hence
\[
  P_i P_j(r_i + r_j - d_{ij})
  = P_i D_j + D_i P_j - \mathcal{H}_0(y,z)\mathcal{H}_0(i,j)
  \le R_{ij}.
\]
Applying \eqref{eq:radial} with rescaled masses $\mu_i P_i$ yields
\[
  \sum_{i,j\in U} \mu_i\mu_j R_{ij}
  \ge \tfrac{1}{2}\sum_{i,j\in U} \mu_i\mu_j \min(P_i D_j, P_j D_i).
\]
For $B_y$, simply center the original Euclidean realization of $\mathcal{H}_0$
at~$z$. Then $r_i=D_i$ and
$R_{ij}=D_j+D_i-K\mathcal{H}(i,j)\ge D_i+D_j-\mathcal{H}_0(i,j)$, so
\eqref{eq:radial} gives
$\sum_{i,j\in B_y}\mu_i\mu_j R_{ij}\ge\tfrac{1}{2}\sum_{i,j\in B_y}\mu_i\mu_j\min(D_i,D_j)$.
By symmetry,
$\sum_{i,j\in B_z}\mu_i\mu_j R_{ij}\ge\tfrac{1}{2}\sum_{i,j\in B_z}\mu_i\mu_j\min(P_i,P_j)$.

\paragraph{Step 2: Upper bound on cross-pair losses.}
Consider $i\in U$ and $j\in B_y$, and abbreviate $P\deq P_i$, $D\deq D_i$, and
$s\deq D_j$. Applying \eqref{eq:strong-triangle} first through~$z$ to bound
$\mathcal{H}(i,j)\le D+s-Ds/2$, and then through~$i$ to bound
$K-P\le D(1-P/2)$ (so $Ks - Ps \le sD(1-P/2)$), we obtain
\begin{align*}
  -R_{ij}
  &\le K(D + s - Ds/2) - D - Ps \\
  &= (K-P)s - KDs/2 - (1-K)D \\
  &\le \tfrac{1}{2} sD(1-P) - (1-K)D(1-s/2).
\end{align*}
(Indeed, $(K-P)s - KDs/2 \le sD(1-P/2) - sD/2 + (1-K)Ds/2 = \tfrac{1}{2}sD(1-P) + (1-K)Ds/2$.)
We now split on~$s$:
\begin{itemize}[leftmargin=2em,itemsep=2pt,topsep=4pt]
  \item If $s\le P+1-K$, then $1-K\ge (s-P)_+$ and $1-s/2\ge 1/2\ge(1-P)/2$,
        so the subtracted term is at least $\tfrac{1}{2}D(1-P)(s-P)_+$, leaving
        $-R_{ij}\le\tfrac{1}{2}D(1-P)\min(P,s)$.
  \item If $s>P+1-K$, then using $\mathcal{H}(i,j)\le 1$ and $K-P\le D(1-P/2)$
        directly gives
        \[
          -R_{ij} \le K - D - Ps
                  \le K - D - P(P+1-K)
                  = (K-P)(1+P) - D
                  \le \tfrac{1}{2}PD(1-P),
        \]
        since $(1-P/2)(1+P)-1 = P(1-P)/2$. Because $s>P+1-K\ge P$, this again
        equals $\tfrac{1}{2}D(1-P)\min(P,s)$.
\end{itemize}
Thus $-R_{ij}\le\tfrac{1}{2}D_i(1-P_i)\min(P_i,D_j)$ in both cases.
Interchanging $y$ and~$z$ gives
$-R_{ij}\le\tfrac{1}{2}P_i(1-D_i)\min(D_i,P_j)$ for $i\in U$ and $j\in B_z$.

\paragraph{Step 3: Completing the square.}
For $i\in U$, set $\alpha_i\deq D_i(1-P_i)$ and $\beta_i\deq P_i(1-D_i)$. We
can split the slack within~$U$ between the two cross interactions because
\[
  \alpha_i\alpha_j\min(P_i,P_j) + \beta_i\beta_j\min(D_i,D_j)
  \le \min(P_i D_j, P_j D_i).
\]
Indeed, bounding $\min(P_i,P_j)\le P_i$ and $\min(D_i,D_j)\le D_j$ (and
dropping $1-P_i, 1-P_j, 1-D_j \le 1$) gives at most
$P_i D_j[D_i + P_j(1-D_i)] \le P_i D_j$; swapping $i,j$ gives $P_j D_i$. Using
the integral identity
$\min(v,w)=\int_0^1 \mathbf{1}_{t\le v}\mathbf{1}_{t\le w}\,\dd t$ on $[0,1]^2$,
the $\alpha$-share of the $U$-slack, the $B_y$-slack, and both ordered cross
sums between $U$ and $B_y$ combine to at least
\[
  \frac{1}{2}\int_0^1 \!\left(
    \sum_{i\in U:\,P_i\ge t} \mu_i\alpha_i
    - \sum_{j\in B_y:\,D_j\ge t} \mu_j
  \right)^2 \dd t \ge 0.
\]
The remaining $\beta$-share, $B_z$-slack, and cross pairs between $U$ and $B_z$
form the exact same square with $(P,D)$ and $(y,z)$ swapped. Hence
$\sum_{i,j}\mu_i\mu_j R_{ij}\ge 0$, proving Lemma~\ref{lem:average}.

\subsection{The two Euclidean estimates}\label{sec:euclidean}

\begin{proof}[Proof of Lemma~\ref{lem:radial}]
The first inequality in \eqref{eq:radial} holds pointwise: since
$r_i+r_j+d_{ij}\le 2(r_i+r_j)\le 4\max(r_i,r_j)$, we have
$4J_{ij}\ge \min(r_i,r_j)$.

For positive semidefiniteness of~$J$ and the second inequality, sites with
$r_i=0$ contribute zero and may be omitted. For $r_i>0$, set unit vectors
$e_i\deq v_i/r_i$. By the law of cosines,
$(r_i+r_j)^2 - d_{ij}^2 = 2r_i r_j(1+\ip{e_i}{e_j})$, so dividing by
$r_i+r_j+d_{ij}$ gives
\[
  r_i + r_j - d_{ij} = 2J_{ij}(1 + \ip{e_i}{e_j}).
\]
Once we know that $J$ is positive semidefinite (i.e., a Gram matrix), its
entrywise (Schur) product with the Gram matrix $(\ip{e_i}{e_j})$ is also
positive semidefinite, so $\sum_{i,j}\mu_i\mu_j J_{ij}\ip{e_i}{e_j}\ge 0$,
immediately yielding the second inequality in \eqref{eq:radial}.

To show that $J$ is a Gram kernel, write $S\deq r_i+r_j$. Since
$d_{ij} = S\sqrt{1 - 2r_i r_j(1+\ip{e_i}{e_j})/S^2}$, we factor
\[
  J_{ij}
  = \frac{r_i r_j}{S}\,F\!\left(\frac{2r_i r_j(1+\ip{e_i}{e_j})}{S^2}\right),
  \qquad\text{where}\quad
  F(t) \deq \frac{1}{1+\sqrt{1-t}}.
\]
For $m\in\{1,2\}$, the Laplace integral
$r_i r_j / S^m = \frac{1}{(m-1)!}\int_0^\infty (r_i e^{-s r_i})(r_j e^{-s r_j})\,s^{m-1}\dd s$
shows that $r_i r_j/S^m$ is a Gram kernel. Entrywise products of Gram kernels
are Gram (via tensor products of realizing vectors), so
$t_{ij}\deq 2r_i r_j(1+\ip{e_i}{e_j})/S^2$ is a Gram kernel taking values in
$[0,1]$. On $[0,1]$, $F(t)$ is the least nonnegative root of
$y=(1+t y^2)/2$; starting from $y_0=0$, the iteration $y_{n+1}=(1+t y_n^2)/2$
increases monotonically to $F(t)$, and every iterate $y_n(t)$ is a polynomial
in~$t$ with nonnegative coefficients. Because nonnegative linear combinations,
entrywise products, and pointwise limits preserve positive semidefiniteness,
$J$ is positive semidefinite.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:uncap}]
It suffices to show that $1 - \mathcal{H}_0(i,j)^2/4$ is a Gram kernel: since
its diagonal equals~$1$, scaling its realizing unit vectors by $\sqrt{2}$
produces Euclidean vectors whose pairwise distances are precisely
$\mathcal{H}_0(i,j)$.

To separate radial and angular coordinates, write $r_i\deq\norm{i}$,
$e_i\deq i/r_i$, $t_i\deq\log r_i$, $t\deq t_i-t_j$, and $\xi\deq\ip{e_i}{e_j}$.
Using \eqref{eq:discount}, $d_{ij}^2/(2r_i r_j) = \cosh t - \xi$, so
$T \deq 1 + \cosh t - \xi = 1 + 2\sinh^2(L_{ij}/2) = \cosh L_{ij} \ge 1$.
Writing $L\deq L_{ij}$ and noting
$\mathcal{H}_0^2/4 = (1-e^{-L})^2 = 1 - 2e^{-L} + e^{-2L} = 2(T-1)e^{-L}$
(from $e^{L}+e^{-L}=2T$), we expand in inverse powers of~$T$:
\[
  1 - \frac{\mathcal{H}_0^2}{4}
  = 1 - 2(T-1)e^{-L}
  = \sum_{k\ge 0} (-1)^k b_{\lceil k/2\rceil} T^{-k-1},
  \qquad
  b_0 \deq 1,\quad
  \frac{b_{j+1}}{b_j} = \frac{2j+1}{2j+4}.
\]
Indeed, the binomial series for $2e^{-L}=2(T-\sqrt{T^2-1})$ gives
$2e^{-L}=\sum_{j\ge 0} b_j T^{-2j-1}$ (with $\sum_{j\ge 0} b_j = 2$ as
$T\downarrow 1$), and multiplying by $T-1$ shifts the odd terms to even ones
while the leading $b_0=1$ cancels the constant~$1$.

Now expand each $T^{-k-1} = (1+\cosh t - \xi)^{-k-1}$ in nonnegative powers
of~$\xi$. The sum of absolute values is bounded by
$(1+\cosh t - \lvert\xi\rvert)^{-k-1}\le 1$. Thus the double series has
absolute sum at most $\sum_{k\ge0} b_{\lceil k/2\rceil}=3$ even at $T=1$,
so we may regroup it. Because every power
$\xi^{m-1}=\ip{e_i}{e_j}^{m-1}$ ($m\ge 1$) is a Gram kernel, it suffices to
show that the radial coefficient of $\xi^{m-1}$ is a Gram kernel in
$t=t_i-t_j$ for every integer $m\ge 1$:
\[
  \sum_{k\ge 0} (-1)^k c_k f_{m+k}(t),
  \qquad
  c_k \deq \binom{m+k-1}{k} b_{\lceil k/2\rceil},
  \qquad
  f_n(t) \deq (1+\cosh t)^{-n}.
\]

Fix arbitrary real weights $a_i$ and set
$Q_n \deq \sum_{i,j} a_i a_j f_n(t_i-t_j)$. Since
$f_1(t_i-t_j) = 2r_i r_j / (r_i+r_j)^2$ is a Gram kernel by the proof of
Lemma~\ref{lem:radial}, every power $f_n=f_1^n$ is Gram and hence $Q_n\ge 0$.
To absorb each odd (negative) term into its two even neighbors, we establish a
weighted log-convexity inequality among three consecutive $Q_n$. Introducing the
differential operator $D_n \deq n^2 - \partial_t^2$ and constant
$d_n\deq n(2n+1)$, direct differentiation gives
\[
  D_n f_n = d_n f_{n+1},
  \qquad
  D_n^2 f_n = d_n\bigl[d_{n+1} f_{n+2} - (2n+1) f_{n+1}\bigr].
\]
Let $v(s)$ be Gram vectors realizing $f_n$ at the finite set of shifts
$\{t_i, t_i\pm\epsilon\}$, and apply Cauchy--Schwarz to the two vectors
$\sum_i a_i v(t_i)$ and $\sum_i a_i(n^2 v(t_i) - \Delta_\epsilon v(t_i))$,
where $\Delta_\epsilon v(t)\deq[v(t+\epsilon)-2v(t)+v(t-\epsilon)]/\epsilon^2$.
In their inner products, $\Delta_\epsilon$ acts on the smooth difference kernel
$f_n(t_i-t_j)$, which has identical second derivatives in both arguments.
Letting $\epsilon\to 0$ yields
\[
  (d_n Q_{n+1})^2
  \le Q_n\bigl[d_n d_{n+1} Q_{n+2} - (2n+1) d_n Q_{n+1}\bigr]
  \le d_n d_{n+1} Q_n Q_{n+2}.
\]
Thus $Q_{n+1}^2\le (d_{n+1}/d_n)Q_n Q_{n+2}$, i.e., the sequence
$\widehat Q_n=(\prod_{j=1}^{n-1}d_j)Q_n$ is log-convex.
For every even $k\ge 0$ and $n=m+k$, the recurrence for $b_j$ gives
\[
  \frac{c_{k+1}^2}{c_k c_{k+2}}
  = \frac{n(k+2)}{(n+1)(k+4)}
  \le \frac{n(2n+1)}{(n+1)(2n+3)}
  = \frac{d_n}{d_{n+1}}
\]
(since $k\le n$ implies $(k+2)/(k+4)\le (2n+1)/(2n+3)$). Multiplying by
$Q_n Q_{n+2}$ and applying AM--GM yields
$2 c_{k+1} Q_{n+1} \le c_k Q_n + c_{k+2} Q_{n+2}$. Summing over all even
$k\ge 0$ bounds every negative odd term by half of each adjacent even term
(leaving $\tfrac{1}{2}c_0 Q_m\ge 0$ unmatched). Thus
$\sum_{k\ge 0}(-1)^k c_k Q_{m+k}\ge 0$, proving positive semidefiniteness of
$1-\mathcal{H}_0^2/4$. Since every Euclidean metric is Ptolemaic
(\Cref{sec:prelim}), $\mathcal{H}_0$ satisfies Ptolemy's inequality.
\end{proof}

\section{The exterior comparison}\label{sec:exterior}

\begin{lemma}\label{lem:exterior}
Let the host be zero, $\norm{x}=1$, and $0<\delta=d_{xz}<1$.
For nonzero sites, masses $\mu_i\ge0$, and
$\delta\le h_i\le\min(1,d_{xi})$,
\[
 \mathcal{H}(x,z)\sum_{i<j}\mu_i\mu_j\mathcal{H}(i,j)\min(h_i,h_j)
 \le\delta\left(\sum_i\mu_i\mathcal{H}(x,i)\right)
             \left(\sum_i\mu_i\mathcal{H}(z,i)\right).
\]
\end{lemma}
\begin{proof}
Increase $h_i$ to $\min(1,d_{xi})$, which can only increase the left side.
Replace $z$ by $x+(1-\eta)(z-x)$ for $0<\eta<1$, so the new $\delta$ satisfies
$\delta<h_i$. At the end let $\eta\downarrow0$ in the original continuous inequality.
Halve every discount and put
\[
 \begin{gathered}
 K=\mathcal{H}(x,z)/2,\quad c_i=\mathcal{H}(x,i)/2,\quad
 D_i=\mathcal{H}(z,i)/2,\quad \mathcal{H}_{ij}=\mathcal{H}(i,j)/2,\\
 a=\delta/K,\qquad s=\norm{z},\qquad W=s/a.
 \end{gathered}
\]
From $\delta/\sqrt{s}=2\sinh(L_{xz}/2)=(1-e^{-L_{xz}})e^{L_{xz}/2}$ and
$1-e^{-L_{xz}}\ge K$ (with equality for $K<1/2$), we have
$s=\delta^2 e^{-L_{xz}}/(1-e^{-L_{xz}})^2\le a^2(1-K)$, with equality for
$K<1/2$. By \eqref{eq:h-bounds}, $\delta/(1+\delta)\le K\le\delta$,
so $1\le a\le1+\delta$ and $a(1-K)=a-\delta\le1$. Hence
\begin{equation}\label{eq:ext-range}
 1\le a\le(1-K)^{-1},\qquad W\le a(1-K)\le1.
\end{equation}
For each ordered pair, including the diagonal, abbreviate
$A=D_i$, $B=D_j$, $m=\min(h_i,h_j)$, $v=m/a>K$, and
$\alpha_i=c_i/v$, $\alpha_j=c_j/v$.
The desired inequality is
$\sum_{i,j}\mu_i\mu_jm(\alpha_iB+\alpha_jA-\mathcal{H}_{ij})\ge0$.

Writing $r_i=\norm{i}\le 1+d_{xi}$, we have
$\sqrt{4r_i+d_{xi}^2}+d_{xi}\le 2(1+d_{xi})$, so
$\mathcal{H}_0(x,i)\ge 2d_{xi}/(1+d_{xi})\ge 2h_i/(1+h_i)\ge 2m/(1+m)$.
Since $2m/(1+m)\le 1$, capping preserves $c_i\ge m/(1+m)$, and hence
$\alpha_i=ac_i/m\ge a/(1+m)\ge a/2$.
For $A<1/2$, writing $d_i=d_{zi}$, put
\begin{equation}\label{eq:ext-rangeX}
 X=sA/d_i=\sqrt{(1-A)s/r_i},\qquad
 1-A\le X\le1,\qquad v\le K+WA/X.
\end{equation}
These follow from the metric and radial bounds for $L$ and
$m\le\delta+d_i$. If $c_i<1/2$, the same bounds imply
$\alpha_i\ge\sqrt{s/r_i}e^{(L_{xz}-L_{xi})/2}\ge X$.
To see $\alpha_i\ge1-aA$, only $c_i=1/2$, $aA<1/2$ require checking,
where $X\ge1-aA$ gives
$v(1-aA)\le K(1-aA)+(1-K)aA\le1/2$.
Thus a pair with $B=1/2$ has
$\alpha_iB+\alpha_jA\ge(1-aA)/2+aA/2\ge \mathcal{H}_{ij}$.
We may restrict to $A,B<1/2$.

\paragraph{A positive semidefinite reduction.}
Let $Y$ denote the analogue of $X$ for $j$, and define
\[
 e=(z-x)/\delta,\quad V_i=X(i-z)/d_i-2KAe,\quad
 f=(1-A)(1-B),\quad Z=(1-f^2)/(2f),
\]
\[
 D=2(v^2-K^2)/W,\qquad E=W+2K^2.
\]
The common shift cancels in $BV_i-AV_j$. Inversion about $z$ and
$2\delta\ip{i-z}{e}\ge m^2-\delta^2-d_i^2$ give
\[
 \norm{BV_i-AV_j}^2=f\,d_{ij}^2/(r_ir_j),\qquad
 \norm{V_i}^2\le(1-D)X^2+2EA^2.
\]
For $h=\mathcal{H}_{ij}\le1/2$, use $h^2/(1-h)\le d_{ij}^2/(r_ir_j)$ and
\[
 (1-f)^2+f^2\frac{h^2}{1-h}-(1-f^2)h
 =\frac{(1-h-f)^2}{1-h}\ge2(1/2-f)_+^2.
\]
Expansion then gives
\[
 \frac Z{AB}(\alpha_iB+\alpha_jA-\mathcal{H}_{ij})
 \ge\ip{V_i}{V_j}+C+S_i+S_j,
\]
where $S_j$ interchanges $(A,X,i)$ and $(B,Y,j)$, and
\[
 C=\frac{1+f^2}{2f}-\frac{AB}2+\frac{(1/2-f)_+^2}{fAB},\qquad
 S_i=\frac B{2A}[1+(D-1)X^2]-EAB-Z\frac{1-\alpha_i}A.
\]
The kernel $mAB/Z$ is positive semidefinite since both
$m=\int_0^1\mathbf1_{t<h_i}\mathbf1_{t<h_j}\,\dd t$ and
$1/Z=2\sum_{r\ge0}f^{2r+1}$ are positive sums of rank-one kernels.
Since $V_i$ is independent of $j$, its inner-product contribution has
nonnegative weighted sum. It remains to prove
\begin{equation}\label{eq:ext-targetS}
 C+S_i+S_j\ge0.
\end{equation}

\paragraph{Uncapped terms.}
If $c_i<1/2$, put $U=1-A$. Then
\begin{equation}\label{eq:ext-Delta}
 S_i=B(1-A/2)-Z+\frac BA\Delta_i,\qquad
 \Delta_i=\frac ZB(\alpha_i-U)-\frac{X^2-U^2}2+\frac D2X^2-EA^2\ge0.
\end{equation}
To prove the inequality, set $y=(v-K)X/(WA)\in[0,1]$ and
$J=X/\alpha_i\le1$. Since
$r_i/a^2\le(1-K)U/X^2$, $c_i^2/(1-c_i)=d_{xi}^2/r_i$ and $d_{xi}\ge av$,
we have $J^2\le vXJ+(1-K)U$. Dividing by $J>0$ gives
\[
 1-vX-(1-K)U\le (1-J)\left(1+\frac{(1-K)U}{J}\right)
 \le (1+U)\frac{\alpha_i-X}{X},
\]
where $(\alpha_i-X)/X=(1-J)/J\ge0$. Thus
\[
 \alpha_i-X\ge\frac X{1+U}\bigl(1-vX-(1-K)U\bigr)_+
=\frac X{1+U}\bigl(A(1-Wy)-K(X-U)\bigr)_+.
\]
Also $Z/B\ge(1+A)/U$, because
$1-f^2-2(1+A)B(1-B)=(B-A(1-B))^2+2AU(1-B)^2$.
Using $(1+A)/(1+U)\ge2A$ and $(1+A)/U\ge1+2KA$ yields
\[
 \frac ZB(\alpha_i-U)\ge X-U+2A^2(1-Wy),\qquad
 \frac{DX^2}{2A^2}=Wy^2+2KyX/A\ge Wy^2+2Ky.
\]
As $(X^2-U^2)/2\le X-U$ and $W\le1$,
\[
 \Delta_i/A^2\ge2(1-W)+W(1-y)^2+2K(y-K)
 \ge(1-y-K)^2+K(2-3K)\ge0.
\]

\paragraph{A common lower bound.}
Use the ratios $r=A/(1-A)$ and $t=B/(1-B)$, both in $(0,1)$, and put
$p=rt$, $g=r+t+p$, $F=g(2+g)$. Thus $f=1/(1+g)$.
Define $e_i=(2/f)[S_i-B(1-A/2)+Z]$ and interchange $i,j$ for $e_j$.
Then $(2/f)(C+S_i+S_j)=M+e_i+e_j$, where
\[
 M=2-p-g^2+\frac{(g-1)_+^2(1+g)}{2p}
 \ \ge\ M_\tau:=\frac{1-p}{2}+\tau(1-g)
 \qquad(0\le\tau\le3/2).
\]
For $g\le1$ use $p\le g$. For $g>1$, $M-M_0$ decreases with $p$ at fixed
$g$, so take $r=t=b=\sqrt{1+g}-1$ by AM--GM. Then
$2b^2(M-M_0)=(1-b^2)(b^2+b-1)^2$.
This settles the case of two uncapped terms by \eqref{eq:ext-Delta}.

\paragraph{Keeping the lower bound on both ratios.}
Take $c_i=1/2$ and let $q=(2v-1)_+$, $w=(1+q)/2$, $\lambda=1/a$.
Then $w\le\lambda\le1$. We retain $\rho=\lambda q$ as a common lower bound.
For $q>0$, \eqref{eq:ext-range}--\eqref{eq:ext-rangeX} give
\[
 r\ge A/X\ge (v-K)/W\ge\lambda(v-K)/(1-K)\ge\rho,
 \qquad t\ge\rho .
\]
On $1-\lambda\le K\le1/2$, the lower bound $2\lambda(v^2-K^2)/(1-K)$
for $D$ is concave, and the upper bound $(1-K)/\lambda+2K^2$ for $E$
is convex. For $q>0$ the endpoint lower bounds for $D$ are
$2(v^2-(1-\lambda)^2)\ge2q$ and $\rho(2+q)$. For $q=0$ use $D\ge0$.
The upper bounds for $2E$ are $2+4(1-\lambda)^2$ and $1+1/\lambda$,
with difference $(1+1/\lambda)-[2+4(1-\lambda)^2]=(1-\lambda)(2\lambda-1)^2/\lambda\ge0$. Thus
\[
 D\ge D_0=\min\{2q,\rho(2+q)\},\qquad
 d=\min(1,D_0),\qquad 2E\le E_0=1+1/\lambda.
\]
Write $c=1/(1+q)$ and $h=1/(\lambda+w)$.
Since $\alpha_i\ge c$ and
$1+(D-1)X^2\ge d+(D_0-d)(1-A)^2$, we obtain $e_i\ge I(r,t)$, where
\[
 I(r,t)=D_0t/r-(1-d)t(2+r)-E_0p+F[(1+r)c-1]/r .
\]
When $j$ is capped we have the bound $e_j\ge I(t,r)$.
Otherwise $\alpha_j\ge1/(\lambda+v)\ge h$ and $U=1-B\le Y\le\min(1,\alpha_j)$.
In \eqref{eq:ext-Delta} use $Y^2-U^2\le(1+U)(\alpha_j-U)$ and
$Z\ge A$. Since $e_j\ge0$, we may multiply its lower bound by $2B\le1$. This gives
\[
 e_j\ge 2r(D_0-E_0t^2)/(1+t)+2[F-(2+t)r]\bigl(h-1/(1+t)\bigr).
\]
To obtain a quadratic in $t$, put $N=1+r(1+D_0-E_0)\ge1-2r\ge-r$.
Division leaves just $2N/(1+t)$ as a fraction.
Using $2/(1+t)=(3-t)/2+(1-t)^2/[2(1+t)]$ and $N/(1+t)\ge-r$
gives the lower bound
\[
 J=2rE_0(1-t)+2h[F-(2+t)r]-2(1+r)^2(1+t)
       +2r+N(3-t)/2-r(1-t)^2/2 .
\]

\paragraph{Two endpoints.}
If $q=0$, then $I(r,t)\ge2r(1-t)+g^2\ge0$ and we are done.
Assume $q>0$. With both terms capped, first decrease $\lambda$ to $w$ at fixed $q$.
This can only decrease $I(r,t)+I(t,r)$ and relax the ratio constraints.
Now fix $\rho=\lambda q$ and define $u$ by $2\rho=u(1+u)$.
Thus $\rho\le q\le u\le1$, with $q=u$ in the doubly capped case.
Keeping $\rho$ fixed lets us vary $q$ without changing the bounds on $r,t$.
In the mixed case replace $c$ in $I$ by its
tangent $(1+2u-q)/(1+u)^2$. Now $I+J$ is concave in $q$ at fixed $\rho$.
Indeed $D_0,d$ are concave, $E_0=1+q/\rho$ is affine and
\[
 h=\frac{2q}{2\rho+q+q^2},\qquad
 h''=\frac{4(q^3-6\rho q-2\rho)}{(2\rho+q+q^2)^3}\le0 .
\]
Since $F-(2+t)r=2t+p+g^2$, all three concave terms have nonnegative multipliers.
At $q=\rho$ use $c=(1-\rho(1-\rho)/20)/(1+\rho)$, since the tangent times
$1+\rho$ is $1-[(u-\rho)/(1+u)]^2\ge1-\rho(1-\rho)/20$ by
$(1+u)^3(2+u)-20u(1-u)\ge2-13u+29u^2>0$.

\paragraph{Large ratios, $\rho\ge3/8$.}
Each capped term can use half of $M_0$. For the mixed case use
$e_j\ge0$ and apply the preceding concavity argument to $I$ alone.
Thus at either endpoint it suffices to show
\[
 L(r,t):=I(r,t)+(1-rt)/4\ge0 .
\]
In fact $L$ increases with $r$. Writing $\kappa=1-c$ gives
\begin{equation}\label{eq:ext-cap-slope}
 L_r=(1+t)^2[2c(1+r)-\kappa]-(1-d+E_0+1/4)t
             +t[\kappa(2+t)-D_0]/r^2 .
\end{equation}
At $q=\rho$, $D_0=2\rho$, $d\ge3/4$, $E_0=2$,
$c(1+r)\ge79/80$ and $\rho/(1+\rho)\le\kappa\le1/2$.
The last term is at least $-2t$. Thus $(1+t)^2\ge4t$ gives $L_r>0$.
At $r=\rho$,
\[
 I(\rho,t)/t=2(1-\rho)-(1-d)(2+\rho)-(1-\rho)F/(20t)\ge0,
\]
since $(1-2\rho)_+(2+\rho)\le1-\rho$ and
$F/t\le3/t+8+4t\le20$.

At $q=u$, $1/2\le u\le1$ and $E_0=1+2/(1+u)$.
We may lower $D_0,d$ to $2u-(1-u)^2/4,1-(1-u)^2/4$,
since $4[\rho(2+u)-2u]+(1-u)^2=(2u-1)(u^2+4u-1)\ge0$.
In \eqref{eq:ext-cap-slope}, the first term is at least
$4t(2+u^2)/(1+u)\ge5t$, the middle term is at least $-8t/3$,
and the last is at least
$-t\kappa(2u-\rho)/\rho^2=-2t(3-u)/(1+u)^3\ge-3t/2$.
It remains to take $r=\rho$. There
\[
 F/t\le4(1+\rho)^2-1+(1-\rho),
\]
since the excess over its value at $t=1$ is
$(1-t)[\rho(2+\rho)/t-(1+\rho)^2]\le1-\rho$.
Substitution, using $(1-\rho t)/t\ge1-\rho$, gives
\[
 \frac{L(\rho,t)}t\ge\frac{u(1-u)}{8(1+u)^2}
 \left[28-6u-7u^2-6u^3+u^4-\frac2u-\frac4{u^2}\right]\ge0 .
\]
The bracket is concave and positive at both endpoints.

\paragraph{Small ratios, $\rho\le3/8$.}
Use $M_{1/2}=1-(r+t)/2-rt$. At $q=u$ we have $u\le1/2$,
$D_0=d=\rho(2+u)$ and $c=h=1/(1+u)$. At $q=\rho$ we have
$D_0=d=2\rho$, $h=2/(3+\rho)$, and use the smaller $c$ specified above.
We will use the following inequality for both configurations:
\begin{equation}\label{eq:ext-shared}
 P(r,t):=M_{1/2}+I(r,t)+J-r/2>0.
\end{equation}
For one capped term this gives $M_{1/2}+I+J>0$ at both endpoints,
so concavity settles the mixed case. With both terms capped,
take $r\le t$ by symmetry. We need only show $I(t,r)\ge J-r/2$ at $q=u$.

\emph{Comparing the two bounds.}
For fixed $t$, the difference $\mathcal D(r)=(1+u)[I(t,r)-J]$ is quadratic with
\[
 \mathcal D(0)=(1-t)(2t-3u+1)/2\ge0,\qquad \mathcal D''/2=(1-t^2)(t-u)/t,
\]
since $t\ge\rho$. Thus $\mathcal D(r)/r\ge \mathcal D(t)/t-(1-t^2)(t-u)_+$.
Write $k=u^2(5+4u+u^2)$, $C=(1+k-5u)/2$, $b=k/4-9u/2$ and
$L=(1+u)/2$. We have $C>0$ by $u^3\ge u/3-2/27$ and completing a square.
Direct substitution gives
\[
 \frac{\mathcal D(t)}t=\frac Ct+b+t\left[2+5u/2+3k/4-3(1-u)t/2-t^2\right].
\]
For $t\le u$ the bracket is at least $A=2+u+u^2/2+3k/4$.
Hence $\mathcal D(r)/r+L\ge C/u+b+A\rho+L$. This last function of $u$ has
second derivative at least $1/u^3\ge8$ (write $k/u=u(5+4u+u^2)$).
Its value and derivative at $1/3$ are $17/243$ and $13/54$, so the tangent
bound with quadratic remainder gives a lower bound of $17/243-(13/54)^2/16>0$.
For $u\le t\le1$, drop $C/t$ and subtract $(1-t^2)(t-u)$.
The resulting lower bound for $\mathcal D(r)/r+L$ is concave in $t$
with second derivative $u-3$. Its endpoint values are
$b+Au+L\ge1/2-2u+9u^2/4>0$ and $k$. This proves the comparison.

\emph{Reducing to $r=\rho$.}
For $\kappa=1-c$ and $\mathcal B=(1+t)[(c+2h)(1+t)-2]$ we have
\begin{align*}
 P_r&=\mathcal Y-1/2+2(r-\rho)\mathcal B+t[\kappa(2+t)-D_0]/r^2,\\
 \mathcal Y&=2\rho \mathcal B+(3D_0+E_0-5)/2+3c
 +[(D_0-5E_0-15)/2+6(c+h)]t+(3c+4h-3/2)t^2 .
\end{align*}
Here $\mathcal B\ge0$ follows by setting $t=\rho$ in its bracket.
The last term in $P_r$ is at least $-\kappa(D_0/\kappa-2)_+^2/(4\rho^2)$
by completing the square. At $q=\rho$ this is at least $-\kappa\ge-9/32$
since $D_0/\kappa\le2(1+\rho)$. At $q=u$ it exceeds $-1/2$ since
$D_0/\kappa=(1+u)^2(2+u)/2\le2+13u/8$ by convexity and
$u/(1+u)^3\le4/27$.

\emph{One tangent for the slope and the boundary.}
It suffices to show $\mathcal Y>1$ and $Q:=P(\rho,t)>0$.
In each endpoint formula use $x=q$. Thus $\rho=x(1+x)/2$ for $q=u$
and $\rho=x$ for $q=\rho$. Hold $t$ fixed and extend $Q$ to $x=0$ by continuity
after cancelling removable factors. With $v=2/7$, write
$T_e f=f(v)+(e-v)f'(v)$ for the tangent in $x$ evaluated at $e$, and
define the quadratic remainder
\[
 \mathcal R_v f(x)=\frac{f(x)-T_x f}{(x-v)^2}
 =\int_0^1(1-\tau)f''(v+\tau(x-v))\,\dd\tau .
\]
At $x=v$ set $\mathcal R_v f(v)=f''(v)/2$. We will show
\begin{equation}\label{eq:ext-common-tangent}
 \mathcal R_v Q\ge0,\qquad \mathcal R_v\mathcal Y\ge-1.
\end{equation}
These bounds let us use the same two comparisons on each interval.
At its endpoints $e=0,1/2$ for $q=u$ and $e=0,3/8$ for $q=\rho$,
\[
 T_e Q>1/50,\qquad T_e\mathcal Y>11/10 .
\]
Both comparisons follow by completing the square in $t$. Explicitly,
for $f=Q-1/50$ or $\mathcal Y-11/10$, put $g(t)=T_e f$.
Substitution gives $g''>1$ in each case. The entries below are strict lower
bounds for $1000\min_{t\in\R}g(t)=1000[g(0)-g'(0)^2/(2g'')]$.
\[
\begin{array}{c|rrrr}
 f\ \backslash\ (q,e)&(u,0)&(u,1/2)&(\rho,0)&(\rho,3/8)\\ \hline
 Q-1/50 &30&1&255&20\\
 \mathcal Y-11/10 &133&194&10&136
\end{array}
\]
Since $T_x$ is affine in $x$ and $(x-v)^2\le4/49$, this gives
$Q>1/50$ and $\mathcal Y>11/10-4/49>1$, as required.

To prove \eqref{eq:ext-common-tangent}, write $s=1+x$, $d=1+v$.
For $q=u$ we have
\[
 \mathcal Y''=\tfrac32 x(t+3)+(1-5t)/2+2(7t^2+7t+4)/s^3>0 .
\]
For $Q$, use $\mathcal R_v(1/s)=1/(sd^2)$ and
$\mathcal R_v(1/s^2)=(2/d+1/s)/(sd^2)$. This gives
\begin{align*}
 \mathcal R_v Q={}&\mathcal R_v\big[x^4(1+(3+t)x/8)\big]
 +\frac{(x+2v)(13+17t+6t^2)}8-\frac{1+3t}4\\
 &+\frac{2+t(t+2)(5-4/d-2/s)}{sd^2}>0 .
\end{align*}
The first term is nonnegative by convexity, $x+2v\ge4/7$,
and $5-4/d-2/s\ge-1/9$.

For $q=\rho$ we instead have
\begin{align*}
 Q''&=2(1-t)+(1+3x)(1+t)^2/10+8(4t^2+11t+9)/(3+x)^3>0,\\
 \mathcal R_v\mathcal Y
 &=\left(\frac1{10}+\frac{11}{10sd^2}\right)(1+t)^2
 -\frac{4(4t^2+9t+6)}{(3+v)^2(3+x)}
 \ge(1/2-3/4)(1+t)^2\ge-1 .
\end{align*}
Here $4t^2+9t+6\le6(1+t)^2$. This proves \eqref{eq:ext-common-tangent},
hence \eqref{eq:ext-shared} and \eqref{eq:ext-targetS}.
\end{proof}
\end{document}